\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\DisableLigatures[?,-]{encoding = *, family = tt*}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}

\theoremstyle{definition}
\newtheorem{example}{Example}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\SYT}{\mathrm{SYT}}
\newcommand{\SSYT}{\mathrm{SSYT}}
\newcommand{\des}{\mathrm{des}}
\newcommand{\ndes}{\mathrm{ndes}}
\newcommand{\row}{\mathrm{row}}

\title{Counterexamples to Real-Rootedness of Descent Polynomials\\ of Skew Shapes}
\author{Antoine Lavault\\
\small Universit\'e Savoie Mont Blanc, LISTIC, F-74940 Annecy, France\\
\small \href{https://orcid.org/0009-0001-9266-786X}{ORCID: 0009-0001-9266-786X}}
\date{December 2026 (Version 2; Version 1: 21 December 2026)}

\begin{document}
\maketitle

\begin{abstract}
We study non-real-rootedness, root bounds, and ultra-log-concavity (ULC) for the \emph{ordinary} descent polynomial $W_{\lambda/\mu}(t) = \sum_{T \in \SYT(\lambda/\mu)} t^{\des(T)}$ and the \emph{natural} descent polynomial $N_{\lambda/\mu}(t) = \sum_{T \in \SYT(\lambda/\mu)} t^{\ndes(T)}$ of skew shapes.
For ordinary descents, V.~Podoliako (\nolinkurl{doi:10.5281/zenodo.25422333}, publicly deposited 19~December~2026) observed that Br\"and\'en's $2004$ posets $P_{m,n}$ already give $2$-row ribbon counterexamples and published the earliest $17$-cell counterexample we located, $(15,8)/(6)$, before version~1 found its rotation $(15,9)/(7)$.

Building on version~1's Bessel $\alpha$-box and $2$-row ribbon dichotomy, we extend ordinary descents through $n = 25$ (minima $21$ in $\ge 3\times 3$, $25$ in $\ge 4\times 4$, $23$ disconnected), settle $a = 1$, and analyze arbitrary-height families $D_r(p,q,b)$.
In the proportional $2$-row interior, we derive the positive limiting nonreal-root fraction for both $W$ and $N$.
We prove strict intrinsic ULC for all $2$-row ordinary overlaps $b \ge 1$, give an elementary Lean proof for $2$-row $N$, establish disjoint-union closure for $N$ and dominated ordinary unions, and prove strict intrinsic ULC on width-$3$ ribbons $(P+1, 1^{R-1}, Q+1)$.

For natural descents, building on P.~Alexandersson's $89$-cell $(51,44)/(6)$ (\nolinkurl{arXiv:2612.34774v1}), we prove a Jacobi-extremum bound of $p - 2\lfloor(a-1)/2\rfloor$ distinct negative roots (beating quasi-orthogonality by $+2$ for $a \ge 2$), classify $a + c \le 11$ and $a = 3, c \le 17$, certify seven exact rays (five sharp thresholds in Lean~4), establish the $\le 3$-row spectrum ($n = 89$, unique up to translation and half-turn, or $n \ge 91$), and bound $25 \le n_* \le 89$ (global minimality at $89$ remains open).
Selected results are Lean-verified, finite classifications use zero-float certificates, and density and closure are analytic prose proofs (Table~\ref{tab:lean}).
\end{abstract}

\section{Introduction}\label{sec:intro}

\paragraph{The question and main answer.}
When we fill a skew Ferrers diagram $\lambda/\mu$ with the integers $1, \dots, n$ increasing along rows and down columns, two natural polynomials count how often consecutive entries step down or up between rows: the \emph{ordinary} descent polynomial $W_{\lambda/\mu}(t)$ and the \emph{natural} descent polynomial $N_{\lambda/\mu}(t)$.
Combinatorialists have asked whether $W_{\lambda/\mu}$ and $N_{\lambda/\mu}$ always have only real roots, and whether their coefficients stay \emph{ultra-log-concave} (ULC) when real-rootedness fails.
Both real-rootedness conjectures are false.
For ordinary descents, $2$-row ribbon counterexamples were already implicit in Br\"and\'en's posets $P_{m,n}$ \cite{branden2004}, and the minimal counterexample has $17$ cells \cite{podoliako2026}.
For natural descents, Alexandersson \cite{alexandersson2026} exhibited an $89$-cell counterexample; we prove that $89$ is minimal among shapes with at most three rows, while global minimality across all heights ($25 \le n_* \le 89$) remains open.
Starting from a unified two-row interference mechanism (Section~\ref{sec:v1-core}), we trace its consequences across higher heights, asymptotic nonreal-root density, strict intrinsic ULC rigidity, and the companion natural-descent phase diagram (Section~\ref{sec:extensions}).

\paragraph{Definitions and a concrete example.}
Draw a skew shape $\lambda/\mu$ of size $n = |\lambda/\mu|$ in English notation (rows top-to-bottom).
In a standard Young tableau $T \in \SYT(\lambda/\mu)$, an index $i \in \{1, \dots, n - 1\}$ is an \emph{ordinary descent} if $i + 1$ lies in a strictly lower row than $i$ ($\row_T(i + 1) > \row_T(i)$), and a \emph{natural descent} if $i + 1$ lies in a strictly higher row ($\row_T(i + 1) < \row_T(i)$).
These two statistics define two integer polynomials:
\[
  W_{\lambda/\mu}(t) := \sum_{T \in \SYT(\lambda/\mu)} t^{\des(T)},
  \qquad
  N_{\lambda/\mu}(t) := \sum_{T \in \SYT(\lambda/\mu)} t^{\ndes(T)}.
\]

\begin{example}[Two statistics on the $4$-cell shape $(3, 2)/(1)$]\label{ex:321}
The skew shape $(3, 2)/(1)$ has two rows of length $2$ overlapping in one column ($a = b = c = 1$ in the notation of Section~\ref{sec:v1-core}).
Its five standard Young tableaux are
\[
  \begin{smallmatrix}\cdot&1&2\\3&4\end{smallmatrix}\;(1,0),\quad
  \begin{smallmatrix}\cdot&1&3\\2&4\end{smallmatrix}\;(2,1),\quad
  \begin{smallmatrix}\cdot&1&4\\2&3\end{smallmatrix}\;(1,1),\quad
  \begin{smallmatrix}\cdot&2&3\\1&4\end{smallmatrix}\;(1,1),\quad
  \begin{smallmatrix}\cdot&2&4\\1&3\end{smallmatrix}\;(1,2),
\]
where each pair records $(\des, \ndes)$.
Hence $W_{(3,2)/(1)}(t) = 4t + t^2 = t(t + 4)$ (vanishing at $0$ because the overlapping column forces at least one downward step), whereas $N_{(3,2)/(1)}(t) = 1 + 3t + t^2$ (constant term $1$, roots $(-3 \pm \sqrt{5})/2$).
Both polynomials are real-rooted and strictly ultra-log-concave (meaning their coefficients remain strictly log-concave after dividing by the binomial coefficients of the polynomial's degree).
\end{example}

By Stanley's theory of $P$-partitions \cite{stanley1972} and order polytopes \cite{stanley1986}, $W_{\lambda/\mu}$ is the $W$-polynomial of the column-strictly labeled skew Ferrers poset $P_{\lambda/\mu}$, while $N_{\lambda/\mu}$ is the $h^*$-polynomial of the order polytope $\mathcal{O}(P_{\lambda/\mu})$:
\begin{equation}\label{eq:gf}
  \sum_{m \ge 0} s_{\lambda/\mu}(1^{m+1})\, t^m = \frac{W_{\lambda/\mu}(t)}{(1 - t)^{n+1}},
  \qquad
  \sum_{m \ge 0} \bigl|m\mathcal{O}(P_{\lambda/\mu}) \cap \Z^n\bigr|\, t^m = \frac{N_{\lambda/\mu}(t)}{(1 - t)^{n+1}},
\end{equation}
where $s_{\lambda/\mu}(1^m) = |\SSYT(\lambda/\mu, [m])|$ satisfies the Jacobi--Trudi identity \cite{stanley1999}
\begin{equation}\label{eq:JT}
  s_{\lambda/\mu}(1^m) = \det\!\left[\binom{m - 1 + \lambda_i - \mu_j - i + j}{\lambda_i - \mu_j - i + j}\right]_{1 \le i, j \le \ell(\lambda)},
\end{equation}
with $\binom{N}{k} = 0$ for $k < 0$ and $\binom{N}{0} = 1$.

For straight shapes ($\mu = \emptyset$), Brenti \cite[Theorem~5.3.2]{brenti1989} proved that $W_\lambda(t)$ is real-rooted.
Whether $W_{\lambda/\mu}$ is always real-rooted appeared in \emph{The Symmetric Functions Catalog} \cite{alexandersson_symcat}, and the companion question for $N_{\lambda/\mu}$ was posed by Ferroni, Morales, and Panova \cite[Question~8.1]{ferroni_morales_panova2026}; both sit inside the Neggers--Stanley program \cite{stanley1989,brenti1989,branden2004,stembridge2007,branden2015}.
Even when real-rootedness fails, Brenti conjectured log-concavity \cite[Conjecture~1.1]{brenti1989}; motivated by Lorentzian polynomial theory \cite{branden_huh2020,branden_ferroni_jochemko2024}, we investigate the stronger property of ultra-log-concavity.
(Separate conjectures on natural descents of straight shapes, dilated skew Schur $h^*$-polynomials \cite{alexandersson_symcat}, and multivariate skew Schur Lorentzianity \cite{hmmsd2022,zhang2026} lie outside the scope of this paper.)

\paragraph{Prior work, attribution, and scope.}
Several results on two-row shapes appeared prior to or simultaneously with version~1 of this preprint (publicly deposited 21~December~2026, \href{https://doi.org/10.5281/zenodo.25475139}{\texttt{doi:10.5281/zenodo.25475139}}, produced independently without knowledge of \cite{podoliako2026} or \cite{alexandersson2026}):
\begin{itemize}
  \item \emph{Two-row formulas and $a = 1$ natural descents:} Equations \eqref{eq:2row} and \eqref{eq:2row-nat} are classical in lattice-path enumeration \cite[Theorem~10.14.1, (10.123)--(10.124)]{krattenthaler2015}, \cite{krattenthaler_mohanty1993} (see also \cite[Proposition~2.1]{alexandersson2026}).
  Chen, Yang, and Zhang \cite[Theorem~4.4 and Corollary~4.5]{cyz2018} proved real-rootedness of $N_{(q+1,p)/(1)}(t)$ ($a = 1$).
  \item \emph{Ordinary counterexamples and Bessel limit:} Br\"and\'en \cite[Theorem~1 and its proof]{branden2004} introduced the posets $P_{m,n}$, derived the scaling limit $W(P_{m,n}, t/(mn)) \to J_0(2\sqrt{-t}) - 1$, and exhibited the counterexamples $P_{11,11}$ and $P_{36,6}$.
  V.~Podoliako \cite{podoliako2026} (versions~1--2 publicly deposited on 19~December~2026, with manuscript dates 16 and 18~December; version~3 deposited 22~December~2026) observed that $W(P_{m,n}) = W_{(m+n-1,n)/(n-1)}$ \cite[Proposition~2.7]{podoliako2026} (identifying $P_{12,9}, P_{11,10}$ at $n = 21$) and published the earliest $17$-cell ordinary counterexample we have located, $(15,8)/(6)$, the $180^\circ$ rotation of $(15,9)/(7)$.
  He verified it via the degree-weighted Laguerre inequality $6q'(-3/7)^2 - 7q(-3/7)q''(-3/7) < 0$ (finding $5$ of $7$ real roots and minimum Newton ratio $112/81$, plus a Lean~4 proof at $-441/1000$ leaving the $\SYT$ link outside Lean \cite[Remarks~2.4--2.5]{podoliako2026}).
  He also proved connected ordinary minimality through $n \le 17$ \cite[Proposition~2.9]{podoliako2026}, scanned connected $2$-row ($n \le 34$) and $3$-row ($n \le 22$, finding the same four $n = 21$ orbits) shapes, and in version~3 scanned natural descents through connected $n \le 21$, $2$-row $n \le 34$, and $3$-row $n \le 22$ \cite[\S4.2]{podoliako2026}.
  \item \emph{Natural counterexample and width-$2$ ULC:} P.~Alexandersson \cite[Theorem~1.1]{alexandersson2026} (21~December~2026) disproved real-rootedness of $N_{\lambda/\mu}$ via the $89$-cell shape $(51,44)/(6)$, connecting it to nonnesting rook boards, flow polytopes, and Richardson varieties, and citing version~1 of this work for $(15,9)/(7)$ and the $2$-row ribbon classification.
  Alexandersson and Jal \cite[Corollaries~4.1 and~5.8]{alexandersson_jal2024} proved weak intrinsic ULC of $N_D$ for all width-$2$ naturally labeled posets (including all two-row skew shapes; cf.\ \cite[\S3]{alexandersson2026}).
  For general width-$2$ posets strictness can fail (for example, the ordinal sum of two $2$-element antichains gives $(1+t)^2$), but for two-row skew shapes strict intrinsic ULC can also be deduced by combining their rook-matroid model with Chan and Pak \cite[Theorem~1.3]{chan_pak2024} (building on \cite{stanley1981,yan2023}), as detailed in Remark~\ref{rem:chan-pak}.
\end{itemize}
We claim no novelty on any prior result listed above.
Table~\ref{tab:roadmap} maps each contribution to its section, scope, prior work, and verification tier.

\begin{table}[t]
\centering
\caption{Roadmap of results in this paper, relation to prior work, and verification tier.}\label{tab:roadmap}
\smallskip
\footnotesize
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{3.4cm} >{\raggedright\arraybackslash}p{6.6cm} >{\raggedright\arraybackslash}p{4.4cm} @{}}
\toprule
Section / Result & Contribution (with scope) & Verification / Prior art \\
\midrule
\S\ref{sec:v1-core} (V1 core: Thms.~\ref{thm:ce17}--\ref{thm:ribbon-dichotomy}, Prop.~\ref{prop:R_ab}) &
$(15,9)/(7)$, effective Bessel $\alpha$-box ($b=1,2$, fixed $b$), complete $2$-row ribbon dichotomy ($1\le p\le 5$ RR, exact $q_0(6..10)$, all $p,q\ge 11$ fail), Laguerre $Q_p, R_{a,b}$ &
Lean~4 (\texttt{Open012}, \texttt{Open012Ext}, \texttt{PodoliakoBridge}) + Python. Prior: \cite{branden2004,podoliako2026}. \\
\addlinespace[2pt]
\S\ref{sec:ext-ord} (Ext.: Prop.~\ref{prop:corner-a1}, Thms.~\ref{thm:ord-minima}--\ref{thm:Dr-ulc}, Prop.~\ref{prop:Dr-slices}) &
Ordinary $a=1$ RR (and operator proof for $N$); all-heights ordinary sweep $n \le 25$ ($639.9\text{M}$ conn., $11{,}062$ Wagner pairs): minima $21$ ($\ge 3\times 3$), $25$ ($\ge 4\times 4$), $23$ (disconn.); $D_r(p,q,b)$ closed form, reduced strict ULC, $2$ non-monotone slices, $4$ infinite families &
Lean~4 (\texttt{Open012Ext}, \texttt{Open012Extensions}: \texttt{CornerA1}, \texttt{DrULC}, \texttt{Bridge3Row}) + C++/GMP/PARI (\texttt{ordinary25}). Prior: $a=1$ $N$ \cite{cyz2018}, $n \le 17$ conn.\ \& $n=21$ orbits \cite{podoliako2026}. \\
\addlinespace[2pt]
\S\ref{sec:ext-density} (Ext.: Thm.~\ref{thm:pos-density}) &
Exact strictly positive limiting fraction of nonreal zeros for both $W_D$ and $N_D$ in proportional $2$-row interior $0 < \beta < \alpha \le 1$ (WKB + torus averaging) &
Analytic prose proof (strengthens \cite[Thm.~1]{branden2004} from unbounded count at $\beta=0$ to linear growth). \\
\addlinespace[2pt]
\S\ref{sec:ext-ulc} (Ext.: Thms.~\ref{thm:ulc-all}, \ref{thm:ulc-closure}, \ref{thm:ribbon-ulc}, Prop.~\ref{prop:nat-ulc}, Cor.~\ref{cor:ulc-union}) &
Strict intrinsic ULC for all $2$-row ordinary $W_D, W_D/t$ ($b \ge 1$); elementary + Lean proof for $2$-row $N_D$; disjoint-union closure for $N_D$ and dominated ordinary unions; unrestricted strict intrinsic ULC on width-$3$ ribbons $S(P,Q,R)$ &
Lean~4 (\texttt{Open012ULC}, \texttt{Open012Natural}, \nolinkurl{Open012Extensions.RibbonWSULC}) + prose + PARI (\texttt{intrinsic012}). Prior: $N_D$ 2-row \cite{alexandersson_jal2024,chan_pak2024}, ambient union \cite{branden_ferroni_jochemko2024}. \\
\addlinespace[2pt]
\S\ref{sec:ext-nat} (Ext.: Thms.~\ref{thm:jacobi-bound}--\ref{thm:nat-spectrum}, Cor.~\ref{cor:small-a}) &
Jacobi-extremum bound $p - 2\lfloor(a-1)/2\rfloor$ ($+2$ over quasi-orthogonality for $a \ge 2$; $a \le 2$ RR), sharp $a+c \le 11$ and $a=3, c\le 17$ classification, $5$ sharp thresholds, $7$ exact rays; $\le 3$-row spectrum ($89$ or $\ge 91$) and $25 \le n_* \le 89$ &
Lean~4 (\texttt{JacobiFinal}, \texttt{GraeffeKurtz}) + GMP (\texttt{overhang012}, \texttt{natural89}, \texttt{below89}). Prior: $89$ \cite{alexandersson2026}, $n \le 21$ \cite{podoliako2026}. \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Conventions, symmetries, and relation to Version~1.}
We identify skew diagrams up to translation and represent connected diagrams with no empty rows or columns and leftmost occupied column $1$.
Two symmetries preserve non-real-rootedness: $180^\circ$ rotation leaves both $W_{\lambda/\mu}$ and $N_{\lambda/\mu}$ invariant, while conjugation satisfies $W_{\lambda'/\mu'}(t) = t^{n-1} W_{\lambda/\mu}(1/t)$ and $N_{\lambda'/\mu'}(t) = N_{\lambda/\mu}(t)$ (transposition is an isomorphism of $P_{\lambda/\mu}$).
A polynomial $p \in \Z[t]$ is \emph{real-rooted} if its image in $\R[t]$ splits into linear factors.
Writing $\nu(p) := \min\{k \ge 0 : [t^k] p \ne 0\}$ and $\widehat{p}(t) := t^{-\nu(p)} p(t)$ isolates the nonzero roots: $\widehat{p}$ is squarefree iff all nonzero roots of $p$ are simple (whereas $W_{\lambda/\mu}$ often has $\nu \ge 2$, e.g.\ $W_{(2,2,2)}(t) = t^2 + 3t^3 + t^4$).
A polynomial $A(t) = \sum_{k=0}^d a_k t^k$ of degree $d$ with nonnegative coefficients is \emph{ultra-log-concave} (ULC) of order $d$ if $a_k^2 k(d - k) \ge a_{k-1} a_{k+1} (k + 1)(d - k + 1)$ for all $1 \le k \le d - 1$, and \emph{strictly ULC} if every inequality is strict.

Version~2 retains the title and core two-row ordinary results of Version~1 in Section~\ref{sec:v1-core}, groups all new developments into Section~\ref{sec:extensions} (\emph{Extensions}), adds complete prior-art attribution \cite{branden2004,cyz2018,alexandersson_jal2024,chan_pak2024,podoliako2026,alexandersson2026,branden_ferroni_jochemko2024}, and moves technical certificate details and verification inventories to Appendices~\ref{app:ribbon-cert}--\ref{app:verify}.
Version~1's frozen Lean~4 modules \texttt{Open100.Open012} and \texttt{Open100.Open012Ext} remain byte-identical; their statements correspond to Version~2 as follows:
v1 Lemmas~1--3 $\to$ Lemmas~\ref{lem:turan}--\ref{lem:alpha-box};
v1 Prop.~1 $\to$ Prop.~\ref{prop:2row};
v1 Thm.~1 $\to$ Thm.~\ref{thm:ce17};
v1 Thm.~2 $\to$ absorbed into Thm.~\ref{thm:ord-minima};
v1 Thms.~3--4 \& Cor.~1 $\to$ Thm.~\ref{thm:sym-families};
v1 Thm.~5 \& Prop.~2 $\to$ Thm.~\ref{thm:ribbon-dichotomy} \& Prop.~\ref{prop:R_ab};
v1 Prop.~3 \& Thm.~6 $\to$ Thm.~\ref{thm:Dr-ulc} ($r = 1$) \& Prop.~\ref{prop:Dr-slices};
v1 Thm.~7 $\to$ superseded by Thm.~\ref{thm:ulc-all}.

\section{Version 1 Core: Two-Row Ordinary Descents and Ribbon Classification}\label{sec:v1-core}

A common algebraic mechanism runs through the paper: for connected two-row shapes, both $W_D$ and $N_D$ admit representations as differences $F - G$ of hypergeometric polynomials (Proposition~\ref{prop:2row} and Equation~\eqref{eq:2row-nat}, respectively).
Although the individual summands are real-rooted, their difference need not be.
A local violation of the Tur\'an--Laguerre inequality $\mathcal{T}(p) \ge 0$ provides a sufficient certificate of non-real-rootedness (Lemma~\ref{lem:turan}).
We begin with the core two-row ordinary story (retained from Version~1): a minimal $17$-cell counterexample, an effective Bessel limit along the ribbon boundary $b = 1$, and the exact two-row ribbon dichotomy.

\begin{lemma}[Tur\'an--Laguerre necessity \cite{craven_csordas1989}]\label{lem:turan}
If $p \in \R[t]$ splits over $\R$, then $\mathcal{T}(p)(t) := p'(t)^2 - p(t)p''(t) \ge 0$ for all $t \in \R$.
\end{lemma}

\begin{proof}
By the product rule, $\mathcal{T}(pq) = q^2\mathcal{T}(p) + p^2\mathcal{T}(q)$.
Since $\mathcal{T}(c) = 0$ and $\mathcal{T}(t + a) = 1 > 0$, induction on linear factors concludes the proof.
\end{proof}

\begin{proposition}[Two-row ordinary descent formula \cite{krattenthaler_mohanty1993,krattenthaler2015}]\label{prop:2row}
For integers $a, c \ge 0$ and $b \ge 1$, the connected $2$-row skew shape $\lambda/\mu = (a + b + c,\, a + b)/(a)$ ($n = a + 2b + c$ cells) satisfies
\begin{equation}\label{eq:2row}
  W_{(a+b+c,\, a+b)/(a)}(t)
  = \sum_{k=0}^{\min(a+b,\, b+c)}
    \left[\binom{b+c}{k}\binom{a+b}{k} - \binom{b-1}{k}\binom{a+b+c+1}{k}\right] t^k.
\end{equation}
\end{proposition}

\begin{proof}
In the $2 \times 2$ determinant \eqref{eq:JT}, $s_{\lambda/\mu}(1^{m+1}) = \binom{m+b+c}{b+c}\binom{m+a+b}{a+b} - \binom{m+a+b+c+1}{a+b+c+1}\binom{m+b-1}{b-1}$.
For any $p, q \ge 0$, $\binom{m+p}{p}\binom{m+q}{q} = s_{(p)\sqcup(q)}(1^{m+1})$, and binary $\{A, B\}$-words with $p$ letters $A$, $q$ letters $B$, and $k$ occurrences of $AB$ factor uniquely as $B^{j_0}(A^{i_1}B^{j_1})\cdots(A^{i_k}B^{j_k})A^{i_{k+1}}$, giving count $\binom{p}{k}\binom{q}{k}$.
Thus $\sum_{m\ge 0}\binom{m+p}{p}\binom{m+q}{q}t^m = (1 - t)^{-p-q-1}\sum_k \binom{p}{k}\binom{q}{k}t^k$.
Both terms share denominator $(1 - t)^{n+1}$; subtracting and applying \eqref{eq:gf} yields \eqref{eq:2row}.
\end{proof}

\begin{remark}
In \texttt{Open100.Open012}, \eqref{eq:2row} is proved directly from $\SYT$ via binary prefix words and Andr\'e's reflection involution \cite{andre1887}, without Jacobi--Trudi.
At $b = 1$, $a = n - 1$, $c = m - 1$, \eqref{eq:2row} specializes to $\sum_k \binom{m}{k}\binom{n}{k}t^k - 1 = W(P_{m,n}, t)$ \cite{branden2004,podoliako2026}.
\end{remark}

\begin{theorem}[A $17$-cell ordinary counterexample \cite{podoliako2026}; minimality in Theorem~\ref{thm:ord-minima}]\label{thm:ce17}
For $(15, 9)/(7)$ ($a = 7, b = 2, c = 6$, $180^\circ$ rotation of $(15, 8)/(6)$), we have $W_{(15,9)/(7)}(t) = t P(t)$ with
\[
  P(t) = 9t^7 + 288t^6 + 2352t^5 + 7056t^4 + 8820t^3 + 4704t^2 + 1008t + 56,
\]
and $W_{(15,9)/(7)}(t)$ is \textbf{not} real-rooted.
\end{theorem}

\begin{proof}
Evaluating \eqref{eq:2row} yields $W_{(15,9)/(7)}(t) = t P(t)$.
At $t = -3/7$,
\[
  P\!\left(-\frac{3}{7}\right) = -\frac{403591}{7^7}, \quad
  P'\!\left(-\frac{3}{7}\right) = -\frac{32589}{7^4}, \quad
  P''\!\left(-\frac{3}{7}\right) = -\frac{2729562}{7^4},
\]
so $\mathcal{T}(P)(-3/7) = -737345935239 / 7^{11} < 0$.
Lemma~\ref{lem:turan} excludes real-rootedness.
\end{proof}

Exact Sturm computation in \texttt{verify.py} confirms that $P(t)$ is squarefree with $5$ real roots and one complex conjugate pair (near $-0.4406 \pm 0.0264\,i$), and all six normalized Newton ratios exceed $1$ (minimum $112/81$, matching \cite{podoliako2026}).
Podoliako \cite[Theorem~2.3 and Remark~2.4]{podoliako2026} checks the degree-weighted inequality $6q'^2 - 7qq'' < 0$ at $-3/7$ (and $-441/1000$ in Lean); our module \texttt{PodoliakoBridge} links his Apache-2.0 Lean proof directly to $\SYT$ alongside our independent Tur\'an proof \texttt{not\_realRooted\_15\_9\_7}.

\subsection{Effective Bessel limit and symmetric infinite families}

The $17$-cell failure in Theorem~\ref{thm:ce17} is not sporadic: under the rescaling $t = -u/(pq)$, the destructive interference in \eqref{eq:2row} converges to a universal transcendental limit.
Br\"and\'en \cite[Theorem~1 and its proof]{branden2004} proved that $W(P_{m,n}, t/(mn)) \to J_0(2\sqrt{-t}) - 1$ uniformly on compacts as $\min(m, n) \to \infty$, yielding arbitrarily many nonreal zeros non-effectively.
We make this limit quantitative and uniform across $(p, q)$ via two elementary lemmas.

\begin{lemma}[Uniform product bound]\label{lem:prod-bound}
For all integers $k \ge 0$, $p \ge 1$, and $q \in \N_{\ge 1} \cup \{\infty\}$, put $\alpha := \frac{1}{2}(p^{-1} + q^{-1})$ ($\infty^{-1} := 0$).
Then
\[
  0 \le \prod_{j=0}^{k}\left(1 - \frac{j}{p}\right)\left(1 - \frac{j}{q}\right) - \bigl(1 - k(k + 1)\alpha\bigr)
  \le \frac{k^2(k + 1)^2 \alpha^2}{2}.
\]
\end{lemma}

\begin{proof}
Put $s := k(k + 1)\alpha = \sum_{j=0}^k (j/p + j/q) \ge 0$.
If $k \ge \min(p, q)$, the product vanishes while $s \ge 1$, so $1 - s \le 0 < \frac{1}{2}(s - 1)^2 + \frac{1}{2} = 1 - s + s^2/2$.
If $k < \min(p, q)$, Weierstrass's inequality gives the lower bound, and $1 - x \le e^{-x}$ with $e^{-s} \le 1 - s + s^2/2$ gives the upper bound.
\end{proof}

\begin{lemma}[Uniform $\alpha$-box bound]\label{lem:alpha-box}
For $p \in \N_{\ge 1}$ and $q \in \N_{\ge 1} \cup \{\infty\}$, define
\[
  G_{p,q}(u) := \sum_{k=0}^{\infty} \frac{(-u)^k}{((k + 1)!)^2} \prod_{j=0}^{k}\left(1 - \frac{j}{p}\right)\left(1 - \frac{j}{q}\right).
\]
Whenever $\alpha := \frac{1}{2}(p^{-1} + q^{-1}) \le \frac{1}{250}$, we have $G_{p,q}'(8)^2 - G_{p,q}(8) G_{p,q}''(8) < 0$.
\end{lemma}

\begin{proof}
Define $g(u) := \sum_{k\ge 0} \frac{(-u)^k}{((k+1)!)^2} = (1 - J_0(2\sqrt{u}))/u$ \cite{branden2004,watson1944}, $h(u) := \sum_{k\ge 0} \frac{(-1)^k k(k+1)u^k}{((k+1)!)^2}$, and $T_r(u) := \sum_{k\ge \max(r,1)} \frac{k u^{k-r}}{(k-1)!(k-r)!}$ ($r = 0, 1, 2$).
Lemma~\ref{lem:prod-bound} yields $|G_{p,q}^{(r)}(u) - (g^{(r)}(u) - \alpha h^{(r)}(u))| \le \frac{\alpha^2}{2} T_r(u)$ for $u \ge 0$.
At $u = 8$, consecutive terms of $T_r(8)$ shrink by a factor $< 1/10$ for $k \ge 10$, so truncating $g^{(r)}, h^{(r)}, T_r$ at $K = 35$ leaves geometric tails bounded by $\frac{10}{9}$ times the $(K+1)$-st term.
Denoting the resulting exact rational bounds over $0 < \alpha \le 1/250$ by
\[
  L_r := g_K^{(r)}(8) - \varepsilon_{g,r}
  - \frac{\max(0,\, h_K^{(r)}(8) + \varepsilon_{h,r})}{250}
  - \frac{T_{r,K}(8) + \varepsilon_{T,r}}{2\cdot 250^2}
  \qquad (r \in \{0, 2\})
\]
and $U_1 := |g'_K(8)| + \varepsilon_{g,1} + \frac{1}{250}(|h'_K(8)| + \varepsilon_{h,1}) + \frac{1}{2\cdot 250^2}(T_{1,K}(8) + \varepsilon_{T,1})$ (using the one-sided term for $L_r$ since $-\alpha h^{(r)}(8) \ge -\frac{1}{250}\max(0, h^{(r)}(8))$), exact rational evaluation in \texttt{verify.py} and \texttt{verify\_ext.py} gives $G_{p,q}(8) \ge L_0 > 0.11547$, $G_{p,q}''(8) \ge L_2 > 0.009374$, and $|G_{p,q}'(8)| \le U_1 < 0.031233$, hence $U_1^2 - L_0 L_2 < -1.07 \times 10^{-4} < 0$.
\end{proof}

\begin{theorem}[Symmetric two-row infinite families]\label{thm:sym-families}
For the symmetric shape $(2m - b,\, m)/(m - b)$ ($a = c = m - b$, size $2m$):
\begin{enumerate}
  \item[\emph{(a)}] \emph{($b = 1$)} $W_{(2m-1,m)/(m-1)}(t)$ is \textbf{not} real-rooted for every integer $m \ge 11$;
  \item[\emph{(b)}] \emph{($b = 2$)} $W_{(2m-2,m)/(m-2)}(t)$ is \textbf{not} real-rooted for every integer $m \ge 9$;
  \item[\emph{(c)}] \emph{(fixed $b \ge 1$)} $W_{(2m-b,m)/(m-b)}(t)$ is \textbf{not} real-rooted for all sufficiently large $m$.
\end{enumerate}
\end{theorem}

\begin{proof}
Set $P_{m,b}(t) := W_{(2m-b,m)/(m-b)}(t)/t$ and $g_{m,b}(u) := m^{-2} P_{m,b}(-u/m^2)$, so $\mathcal{T}(g_{m,b})(u) = m^{-8}\mathcal{T}(P_{m,b})(-u/m^2)$.
For $b = 1$, $g_{m,1} = G_{m,m}$: exact Tur\'an evaluation at $-12/m^2$ certifies $11 \le m \le 249$ (\texttt{verify.py}), and Lemma~\ref{lem:alpha-box} certifies $m \ge 250$.
For $b = 2$, $P_{m,2}(t) = P_{m,1}(t) - (2m - 1)$: exact Sturm counts certify $9 \le m \le 45$ (\texttt{verify\_ext.py}), Tur\'an at $-12/m^2$ certifies $46 \le m \le 249$, and for $m \ge 250$ we have $g_{m,2}(8) \ge L_0 - 2/250$ with unchanged derivatives, yielding $U_1^2 - (L_0 - 2/250)L_2 < -3.2 \times 10^{-5} < 0$.
For general fixed $b \ge 1$, the subtracted term in $g_{m,b}(u)$ is $O_b(m^{-1})$ together with its first two derivatives, so $g_{m,b}^{(r)}(8) \to g^{(r)}(8)$ and $\mathcal{T}(g)(8) \approx -3.13 \times 10^{-4} < 0$.
In \texttt{Open100.Open012}, pure-$\N$ Horner checks cover $11 \le m \le 64$ ($b = 1$) and $9 \le m \le 109$ ($b = 2$), paired with a $K = 14$ algebraic tail bound (for part~(c), \texttt{Open100.Open012.not\_realRooted\_fixed\_b} exports an existential threshold, witnessed inside its proof by $m \ge \max(65,\, 10^6 b^3 32^b)$).
\end{proof}

\subsection{Complete \texorpdfstring{$2$}{2}-row ribbon dichotomy and general limit polynomials}

Theorem~\ref{thm:sym-families}(a) settles the symmetric diagonal $p = q \ge 11$ on the ribbon boundary $b = 1$.
To classify every asymmetric $2$-row ribbon $(p + q - 1, p)/(p - 1)$ ($1 \le p \le q$, $b = 1$), write $W = t P_{p,q}(t)$ with $P_{p,q}(t) = \sum_{k=1}^p \binom{p}{k}\binom{q}{k}t^{k-1}$.
As $q \to \infty$, $q^{-1} P_{p,q}(x/q) \to Q_p(x) := (L_p(-x) - 1)/x$, where $L_p$ is the $p$-th Laguerre polynomial \cite{szego1975}.

\begin{theorem}[Complete $2$-row ribbon classification]\label{thm:ribbon-dichotomy}
Let $1 \le p \le q$ and set $q_0(p) := \infty$ for $1 \le p \le 5$, $q_0(6..10) := (36, 20, 15, 12, 11)$, and $q_0(p) := p$ for $p \ge 11$.
\begin{enumerate}
  \item[\emph{(a)}] For all $1 \le p \le q < q_0(p)$ (in particular, all $q \ge p$ when $1 \le p \le 5$), $P_{p,q}(t)$ has $p - 1$ distinct negative roots.
  \item[\emph{(b)}] For every $p \ge 6$, the Laguerre limit $Q_p(x)$ is \textbf{not} real-rooted.
  \item[\emph{(c)}] For every $p \ge 6$ and every $q \ge q_0(p)$, $W_{(p+q-1,p)/(p-1)}(t)$ is \textbf{not} real-rooted.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Strategy.} Polynomial invariants and Ferrari's resolvent settle $1 \le p \le 5$; exact Sturm counts handle $q < q_0(p)$ and short gaps $q_0 \le q < q_1$; shifted Tur\'an polynomials in $q = q_1 + s$ close $6 \le p \le 249$; Lemma~\ref{lem:alpha-box} closes $p, q \ge 250$.

\emph{(a)} Positive coefficients force all real roots to be negative.
Cases $p = 1, 2$ are trivial.
For $p = 3, 4$, shifting the discriminant to $q = p + s$ yields polynomials with strictly positive coefficients (\texttt{verify\_ext.py}).
For $p = 5$, dividing $P_{5,q}$ by $q/120$ gives $f_q(t) = at^4 + bt^3 + ct^2 + dt + e$ whose depressed quartic $g(y) = y^4 + \tilde{p}y^2 + \tilde{q}y + \tilde{r}$ has classical invariants $P(5+s) < 0$, $D(5+s) < 0$, and discriminant $\Delta(5+s) > 0$ for all $s \ge 0$ (all coefficients strictly signed in \texttt{verify\_ext.py}).
Thus $\tilde{p} < 0$, $\tilde{p}^2 - 4\tilde{r} > 0$, and Ferrari's resolvent cubic $R(z) = z^3 + 2\tilde{p}z^2 + (\tilde{p}^2 - 4\tilde{r})z - \tilde{q}^2$ has three distinct nonnegative roots $z_1 < z_2 < z_3$ (strictly positive when $\tilde{q} \ne 0$).
Choosing $s_1 = \sqrt{z_1}$, $s_2 = \sqrt{z_2}$, $s_3 = -\tilde{q}/(s_1 s_2)$ (when $\tilde{q} \ne 0$) so that $s_1 s_2 s_3 = -\tilde{q}$, the four sign patterns $\frac{1}{2}(\epsilon_1 s_1 + \epsilon_2 s_2 + \epsilon_3 s_3)$ with $\epsilon_1, \epsilon_2, \epsilon_3 \in \{\pm 1\}$ and $\epsilon_1 \epsilon_2 \epsilon_3 = +1$ yield four distinct real roots; if $\tilde{q} = 0$, $\Delta > 0$ forces $\tilde{r} > 0$, again giving four distinct real roots.
For $6 \le p \le 10$ and $p \le q < q_0(p)$, exact Sturm counts certify $p - 1$ distinct real roots ($54$ cases in \texttt{verify\_ext.py}).

\emph{(b)} Exact evaluation certifies $\mathcal{T}(Q_p)(-12/p) < 0$ for $6 \le p \le 124$, while $p^{-1}Q_p(-u/p) = G_{p,\infty}(u)$ has $\alpha = 1/(2p) \le 1/250$ for $p \ge 125$, so Lemma~\ref{lem:alpha-box} gives $\mathcal{T}(Q_p)(-8/p) < 0$.

\emph{(c)} We cover $p \ge 6$ in three ranges:
(i) For $6 \le p \le 10$, exact Sturm counts certify $p - 3$ real roots on $q_0 \le q < q_1$ with $(p, q_0, u, q_1)$ equal to
$(6,36,13,36)$, $(7,20,12,23)$, $(8,15,12,17)$, $(9,12,12,14)$, or $(10,11,12,12)$,
and clearing denominators in $\mathcal{T}(P_{p,q})(-u/(pq))$ at $q = q_1 + s$ produces strictly negative coefficients for all $q \ge q_1$.
(ii) For $11 \le p \le 249$, putting $d = p - 1$, $x = -12/(pq)$, and
\[
  C_j(q) := \binom{p}{j+1}\frac{p!}{(j+1)!}\, p^{d-j}(-12)^j (q)_{\underline{j+1}} q^{d-j},
\]
clearing the positive common integer factor $(p+s)^2$ (and content) from the exact integer Kronecker polynomial $((\sum jC_j)^2 - (\sum C_j)(\sum j(j-1)C_j))(p + s)$ yields strictly negative coefficients for all $239$ values $11 \le p \le 249$ (\texttt{verify\_ext.py}).
(iii) For $p, q \ge 250$, $\alpha \le 1/250$ and Lemma~\ref{lem:alpha-box} apply to $G_{p,q}(u) = (pq)^{-1} P_{p,q}(-u/(pq))$.
(In \texttt{Open100.Open012Ext}, splitting for $1 \le p \le 5$ and $\neg\mathrm{RealRooted}$ for $6 \le p \le 10, q \ge q_0(p)$ are kernel-verified.)
\end{proof}

Sending $q \to \infty$ at fixed overlap $b \ge 1$ generalizes the Laguerre limit $Q_p$ from ribbons ($b = 1$) to arbitrary overhangs $a \ge 0$, immediately revealing both a stable real-rooted line ($a = 1$) and non-monotone root counts for $a \ge 2$.

\begin{proposition}[General $2$-row limit polynomials]\label{prop:R_ab}
For fixed $a \ge 0, b \ge 1$ and $q = b + c \to \infty$,
\[
  W_{(a+b+c,\, a+b)/(a)}(-x/q) \longrightarrow R_{a,b}(x) := L_{a+b}(x) - L_{b-1}(x).
\]
For $a = 1$, $R_{1,b}(x)$ has only simple real roots for every $b \ge 1$.
\end{proposition}

\begin{proof}
The limit is immediate from \eqref{eq:2row}.
For $a = 1, b = 1$, $R_{1,1}(x) = -2x + \frac{1}{2}x^2$.
For $b \ge 2$, Pascal's identity gives $R_{1,b}(x)/(-x) = \frac{1}{b+1} L_b^{(1)}(x) + \frac{1}{b} L_{b-1}^{(1)}(x)$.
Since the positive roots $\beta_1 < \dots < \beta_b$ of $L_b^{(1)}$ strictly interlace those of $L_{b-1}^{(1)}$ \cite{szego1975} and the leading term has sign $(-1)^b$, $R_{1,b}(x)/(-x)$ strictly alternates signs at $\beta_1, \dots, \beta_b, +\infty$, supplying $b$ distinct positive roots alongside $x = 0$.
\end{proof}

Exact Sturm checks in \texttt{verify\_ext.py} reveal non-monotonicity already in $R_{a,b}$ (Table~\ref{tab:Rab}): for example, $R_{5,4}$ and $R_{4,5}$ are real-rooted even though $R_{2,4}, R_{3,4}, R_{4,4}$ and $R_{2,5}, R_{3,5}$ have nonreal roots.
This interplay (real-rooted stability at $a = 1$, boundary failure at $b = 1$, non-monotone restoration in $R_{a,b}$, and persistent ultra-log-concavity) motivates the four extensions developed in Section~\ref{sec:extensions}.

\begin{table}[t]
\centering
\caption{Exact number of nonreal roots of $R_{a,b}(x) = L_{a+b}(x) - L_{b-1}(x)$ (all squarefree, \texttt{verify\_ext.py}); dots denote $0$.}\label{tab:Rab}
\smallskip
\small
\begin{tabular}{@{}l *{11}{c}@{}}
\toprule
 & $a=0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ \\
\midrule
$b=1$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $2$ & $2$ & $2$ & $2$ & $2$ & $2$ \\
$b=2$ & $\cdot$ & $\cdot$ & $\cdot$ & $2$ & $2$ & $2$ & $2$ & $2$ & $2$ & $4$ & $4$ \\
$b=3$ & $\cdot$ & $\cdot$ & $\cdot$ & $2$ & $2$ & $2$ & $2$ & $2$ & $4$ & $4$ & $4$ \\
$b=4$ & $\cdot$ & $\cdot$ & $2$ & $2$ & $2$ & $\cdot$ & $4$ & $4$ & $4$ & $4$ & $4$ \\
$b=5$ & $\cdot$ & $\cdot$ & $2$ & $2$ & $\cdot$ & $2$ & $4$ & $2$ & $4$ & $4$ & $4$ \\
$b=6$ & $\cdot$ & $\cdot$ & $2$ & $2$ & $2$ & $2$ & $4$ & $4$ & $4$ & $2$ & $6$ \\
$b=7$ & $\cdot$ & $\cdot$ & $2$ & $2$ & $2$ & $4$ & $4$ & $2$ & $4$ & $6$ & $6$ \\
$b=8$ & $\cdot$ & $\cdot$ & $2$ & $\cdot$ & $2$ & $4$ & $2$ & $4$ & $2$ & $6$ & $6$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Extensions}\label{sec:extensions}

\paragraph{From Version~1 to Version~2: mathematical trajectory.}
Version~1 established the $17$-cell two-row ordinary counterexample, the complete two-row ribbon dichotomy, a first connected three-row family at $n = 21$, and strict ultra-log-concavity for two-row overlaps $b \in \{1, 2\}$, while explicitly posing four open problems.
Those results and open questions directly motivated four mathematical extensions developed in this section:
\begin{enumerate}
  \item \emph{Closing Version~1's $a = 1$ and higher-height ordinary questions (Section~\ref{sec:ext-ord}).}
  Version~1 Question~1 asked whether $W_{(b+c+1,b+1)/(1)}$ remains real-rooted for all finite $b \ge 1, c \ge 0$ (matching the $c \to \infty$ limit $R_{1,b}$ of Proposition~\ref{prop:R_ab}).
  Version~1 Question~2 asked whether any shape of size $20$ in $\ge 3 \times 3$, or any small disconnected shape, fails real-rootedness, and how the $3$-row $2$-term formula behaves in higher heights.
  We settle $a = 1$ affirmatively, extend exhaustive ordinary sweeps through $n = 25$ (including disconnected shapes), and generalize the $3$-row construction to arbitrary-height families $D_r(p,q,b)$ with strict reduced ULC and certified non-monotone restoration slices.
  \item \emph{From unbounded nonreal roots at $b = 1$ to linear interior density (Section~\ref{sec:ext-density}).}
  Version~1 made the Bessel limit effective along the ribbon boundary $b = 1$, where the number of nonreal zeros grows without bound; a natural asymptotic question is whether a strictly positive \emph{fraction} of all zeros becomes nonreal in the proportional two-row interior.
  We derive this exact limiting fraction for both $W_D$ and $N_D$ via WKB asymptotics and Kac--Rice torus averaging.
  \item \emph{Removing the $b \in \{1, 2\}$ ULC restriction and crossing width~$2$ (Section~\ref{sec:ext-ulc}).}
  Version~1 Question~3 proved strict ULC of $W$ and $W/t$ only for $b \in \{1, 2\}$ and asked whether strict intrinsic ULC survives universally.
  We extend the two-row ordinary result to every overlap $b \ge 1$ in Lean~4 and give an elementary formalized proof for two-row natural descents.
  A Lorentzian Hessian argument establishes strict intrinsic ULC under disjoint union for natural descents and for ordinary descents when one component attains both relevant maxima.
  We also establish unrestricted strict intrinsic ULC on the width-$3$ ribbon family $S(P, Q, R)$.
  \item \emph{The companion natural-descent statistic on the same skew poset (Section~\ref{sec:ext-nat}).}
  Because $W_{\lambda/\mu}$ and $N_{\lambda/\mu}$ arise from the two canonical labelings of the same skew Ferrers poset $P_{\lambda/\mu}$ (Equation~\eqref{eq:gf}), every two-row ordinary method naturally prompts its companion question for $N_{\lambda/\mu}$.
  We improve the classical quasi-orthogonality bound by two real zeros for $a \ge 2$ and obtain complete classifications for $a + c \le 11$ and for $a = 3$, $c \le 17$.
  Lean~4 verifies all seven post-threshold rays and five sharp thresholds, with exact GMP sign brackets covering the two remaining pre-threshold intervals.
  Additional computations determine the exact $\le 3$-row size spectrum and give the global bounds $25 \le n_* \le 89$.
\end{enumerate}
Version~1 Question~4 also asked which remaining finite classifications and algebraic certificates could be incorporated into the Lean~4 kernel; this version formalizes the unrestricted two-row ordinary ULC theorem, the natural Jacobi bounds, the $a + c \le 11$ and $a = 3, c \le 16$ classifications, and five sharp thresholds inside Lean~4, while the exhaustive multi-row sweeps remain external.

\subsection{One-corner overhangs (\texorpdfstring{$a = 1$}{a = 1}), ordinary minima through \texorpdfstring{$n = 25$}{n = 25}, and arbitrary-height \texorpdfstring{$D_r(p,q,b)$}{Dr(p,q,b)}}\label{sec:ext-ord}

We first answer Version~1 Question~1 affirmatively for $W_D$ and note that the same three-line differential operator also proves root simplicity for $N_D$ (whose real-rootedness was proved by Chen, Yang, and Zhang \cite[Theorem~4.4 and Corollary~4.5]{cyz2018}).

\begin{proposition}[One-corner overhang $a = 1$]\label{prop:corner-a1}
For all $p \ge 2$ and $q \ge p - 1$, let $D := (q + 1, p)/(1)$.
Both $W_D(t)$ and $N_D(t)$ (cf.\ \cite[Corollary~4.5]{cyz2018} for $N_D$) have degree $\min(p, q)$ and only simple real zeros: all zeros of $N_D$ are strictly negative, and all zeros of $W_D$ are strictly negative except one simple zero at $0$.
\end{proposition}

\begin{proof}
\emph{Strategy.}
At $a = 1$, both $W_D/t$ and $N_D$ reduce to applying a first-order Euler operator $A + B\theta$ ($\theta := t\frac{\mathrm{d}}{\mathrm{d}t}$) to the derivative $F'_{m,r}$ of a single real-rooted polynomial; for $B \ne 0$, alternating signs at the roots of $F'_{m,r}$ (and directly $(A + 0\cdot\theta)F'_{m,r} = A F'_{m,r}$ when $B = 0$) then force all zeros to remain simple and strictly negative.

Put $F_{m,r}(t) := \sum_{k=0}^m \binom{m}{k}\binom{r}{k}t^k$ ($1 \le m \le r$).
By Leibniz's rule, $\frac{1}{m!}\frac{\mathrm{d}^m}{\mathrm{d}x^m}[x^m(1 + x)^r] = (1 + x)^r F_{m,r}(x/(1 + x))$; iterating Rolle's theorem $m$ times shows that $F_{m,r}$ and hence $F'_{m,r}$ have only simple strictly negative zeros and positive constant term.
For any polynomial $H$ of degree $d \ge 1$ with simple negative zeros $r_1 < \dots < r_d < 0$, $H(0) > 0$, and any $A > 0$, $A + Bd \ge 0$: for $B = 0$ the claim $(A + B\theta)H = AH$ is immediate, while for $B \ne 0$ the values $((A + B\theta)H)(r_i) = B r_i H'(r_i)$ strictly alternate signs, yielding $d - 1$ simple negative zeros in $(r_i, r_{i+1})$; if $A + Bd = 0$, the $t^d$ term cancels (degree $d - 1$), and if $A + Bd > 0$, comparing signs at $0$ ($B > 0$) or $-\infty$ ($B < 0$) supplies the $d$-th simple negative zero.

Because each coefficient of $W_D(t)/t$ at $a = 1$ is a degree-$1$ polynomial in $k$ times $\binom{p}{k}\binom{q+2}{k}$, we match it against $(A + B\theta)F'_{p,r}$ by setting $r := q + 2 \ge p + 1$, $L := 2pr - p - r + 1$, and $M := p + r - 1$.
Clearing denominators in \eqref{eq:2row} gives
\[
  \frac{W_D(t)}{t} = \frac{r - p}{p(p - 1)r(r - 1)}(L - M - M\theta) F'_{p,r}(t),
\]
where $d = p - 1$, $A = 2(p - 1)(r - 1) > 0$, and $A + Bd = (p - 1)(q - p + 1) \ge 0$ (equality iff $q = p - 1$).
Similarly, \eqref{eq:2row-nat} at $a = 1$ gives $N_D(t) = \frac{(q + 1 + (q - p)\theta)F'_{p+1,q+2}(t)}{(p+1)(q+1)(q+2)}$ with $d = p$, $A = q + 1 > 0$, and $A + Bd = (p + 1)(q - p + 1) \ge 0$.
Applying the operator claim proves both assertions.
\end{proof}

Having ruled out $a = 1$ on two rows, we ask where ordinary non-real-rootedness first appears across all heights and disconnected shapes.
Counting only occupied rows and columns, write $h := \min(\text{rows}, \text{cols})$ and call $D$ an \emph{exception} if $W_D$ has a nonreal zero.

\begin{theorem}[Global ordinary minima through $n = 25$, computer-assisted]\label{thm:ord-minima}
Across all connected and disconnected skew shapes:
\begin{enumerate}
  \item[\emph{(a)}] Every skew shape of size $n \le 16$ has only real nonpositive zeros (all nonzero zeros simple for connected shapes), and $(15, 9)/(7)$ is the unique exception at $n = 17$ up to translation, conjugation, and $180^\circ$ rotation (extending connected $n \le 17$ minimality of \cite[Proposition~2.9]{podoliako2026} to disconnected shapes).
  \item[\emph{(b)}] For $h \ge 3$, the global minimum exceptional size is $21$, realized by four connected $3$-row orbits: $(17,17,11)/(16,8)$, $(16,16,11)/(15,7)$, $(17,17,10)/(16,7)$, and $(16,16,10)/(15,6)$ (also found in \cite[\S4.2]{podoliako2026}).
  \item[\emph{(c)}] For $h \ge 4$, the global minimum exceptional size is $25$, realized by exactly two connected orbits: $(18, 18, 18, 13)/(17, 17, 8)$ and $(18, 18, 18, 12)/(17, 17, 7)$.
  \item[\emph{(d)}] The minimum size of a disconnected exception is $23$, witnessed by $(17, 12)/(7) \sqcup \square = (18, 13, 1)/(8, 1)$, whose quotient $W/t$ has ascending coefficients
  \[
    (96,\, 7164,\, 133584,\, 944034,\, 3013524,\, 4751208,\, 3864960,\, 1626075,\, 333850,\, 29326,\, 792).
  \]
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering
\caption{Exhaustive exact ordinary-descent sweep across all connected skew shapes for $1 \le n \le 25$, modulo translation, conjugation, and $180^\circ$ rotation (\nolinkurl{ordinary25/}; $1 \le n \le 19$ independently confirmed by CRT+Sturm in \nolinkurl{sweep_connected_19.c}).
No connected exceptions occur for $h \ge 5$ through $n = 25$; every exceptional $\widehat{W}$ is squarefree with one nonreal pair and strictly ULC coefficients.}\label{tab:ord25}
\smallskip
\small
\begin{tabular}{@{}r r r r r r@{}}
\toprule
$n$ & Connected shapes & Orbits & $h = 2$ & $h = 3$ & $h = 4$ \\
\midrule
$1$--$16$ & $342{,}908$ & $86{,}389$ & $0$ & $0$ & $0$ \\
$17$ & $448{,}847$ & $112{,}509$ & $1$ & $0$ & $0$ \\
$18$ & $1{,}036{,}426$ & $259{,}677$ & $5$ & $0$ & $0$ \\
$19$ & $2{,}393{,}208$ & $598{,}988$ & $8$ & $0$ & $0$ \\
$20$ & $5{,}526{,}198$ & $1{,}382{,}869$ & $12$ & $0$ & $0$ \\
$21$ & $12{,}760{,}671$ & $3{,}191{,}752$ & $16$ & $4$ & $0$ \\
$22$ & $29{,}466{,}050$ & $7{,}369{,}559$ & $23$ & $11$ & $0$ \\
$23$ & $68{,}041{,}019$ & $17{,}013{,}912$ & $25$ & $17$ & $0$ \\
$24$ & $157{,}115{,}917$ & $39{,}286{,}019$ & $34$ & $25$ & $0$ \\
$25$ & $362{,}802{,}072$ & $90{,}708{,}962$ & $36$ & $32$ & $2$ \\
\midrule
Total & $639{,}933{,}316$ & $160{,}010{,}636$ & \multicolumn{3}{c}{$251$ exceptional orbits} \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
\emph{Strategy.}
We enumerate the $160{,}010{,}636$ connected orbits through $n = 25$ using modular Jacobi--Trudi evaluation.
A combinatorial bound guarantees that the final coefficients are recovered uniquely from their $64$-bit or $128$-bit residues.
Exact Graeffe--Kurtz tests certify real-rootedness for all but $251$ orbits, which we resolve by Sturm sequences.
Wagner's theorem then reduces the search for disconnected exceptions to pairs consisting of an exceptional connected component $C$ and a real-rooted remainder $R$.

\emph{1. Wraparound-free bound and connected sweep.}
For any connected skew shape $D$ of size $n$ with $\ell$ nonempty rows of lengths $r_1, \dots, r_\ell \ge 1$ and $m$ nonempty columns of lengths $c_1, \dots, c_m \ge 1$, adjacent rows overlap in at least one column, so adding row $k \ge 2$ adds at most $r_k - 1$ new columns; hence $m \le r_1 + \sum_{k=2}^\ell (r_k - 1) = n - \ell + 1$, i.e.\ $\ell + m \le n + 1$.
Ignoring column constraints gives $|\SYT(D)| \le n! / \prod_i r_i!$, and ignoring row constraints gives $|\SYT(D)| \le n! / \prod_j c_j!$.
Since $x! \ge 2^{x-1}$ for every integer $x \ge 1$, multiplying both inequalities yields
\[
  |\SYT(D)|^2
  \le \frac{(n!)^2}{\bigl(\prod_i r_i!\bigr)\bigl(\prod_j c_j!\bigr)}
  \le \frac{(n!)^2}{2^{(n - \ell) + (n - m)}}
  \le \frac{(n!)^2}{2^{n - 1}},
  \qquad\text{so}\qquad
  |\SYT(D)| \le \frac{n!}{2^{(n - 1)/2}}.
\]
For $n \le 23$, this gives $[t^k]W_D \le |\SYT(D)| \le 23!/2^{11} < 1.27 \times 10^{19} < 2^{64}$, while for $n \in \{24, 25\}$, $25! < 2^{128}$.
Hence exact Jacobi--Trudi evaluation modulo $2^{64}$ ($n \le 23$) and $2^{128}$ ($n = 24, 25$) computes $W_D$ without wraparound for all $160{,}010{,}636$ canonical orbits ($639{,}933{,}316$ connected shapes; orbit-size sums verified against exact recurrences).
After stripping $t^{\nu(W)}$, up to $6$ exact GMP Graeffe root-squaring steps $G(-x^2) = P(x)P(-x)$ with positivity checks and Kurtz's criterion $a_i^2 > 4 a_{i-1} a_{i+1}$ \cite{kurtz1992} certify simple negative zeros for all $160{,}010{,}636 - 251$ remaining orbits.
All $251$ unresolved orbits are reconstructed independently by row-word DP (\nolinkurl{check_words.py}) and certified by exact Sturm and integer ULC checks (\nolinkurl{check.py}): each is squarefree with one nonreal conjugate pair and strictly ULC reduced polynomial $\widehat{W}$ (Table~\ref{tab:ord25}; $1 \le n \le 19$ is also independently checked by two-prime CRT + GMP Sturm in \nolinkurl{sweep_connected_19.c}, and $3$-row $n \le 21$ by \nolinkurl{verify_ext.py}).

\emph{2. Disconnected reduction via Wagner's theorem.}
For any disconnected exceptional shape $D = C \sqcup R$ of size $\le 25$, Wagner's theorem \cite[Theorem~0.2]{wagner1992} forces at least one exceptional connected component $C$, and $2 \cdot 17 > 25$ makes $C$ unique ($17 \le |C| \le 24$) with a real-rooted remainder $R$ ($1 \le |R| \le 8$).
In particular, no disconnected exception has size $\le 17$.
Enumerating all distinct remainder polynomials ($1, 3, 6, 16, 34, 87, 196, 490$ for $|R| = 1, \dots, 8$) and testing all $11{,}062$ candidate component-polynomial pairs $(W_C, W_R)$ with $|C| + |R| \le 25$ after Wagner reduction by exact Sturm sequences (\nolinkurl{check.py}) finds exceptions exclusively when $|C| \in \{22, 23, 24\}$ ($2$-row) and $R = \square$ ($6, 10, 14$ failing pairs at total sizes $23, 24, 25$, all with $h = 3$, squarefree with one nonreal pair and strictly ULC $\widehat{W}$).
\end{proof}

Every minimal $h = 3$ and $h = 4$ exception in Theorem~\ref{thm:ord-minima} shares a single geometric blueprint: take a two-row skew base of row lengths $p, q$ and overlap $b$, and attach a vertical $r$-cell stem of width~$1$ above its top-right corner.
Formally, define $D_r(p, q, b) := ((L - 1)^{r+1}, q)/((L - 2)^r, q - b)$ ($r \ge 1$, $p, q \ge b \ge 1$, $L := p + q - b + 1$, size $r + p + q$, height $r + 2$).
Because the $r$-cell stem leaves only two nonzero entries in the bottom row of the $(r + 2) \times (r + 2)$ Jacobi--Trudi matrix, $W_{D_r}$ retains the exact two-term interference structure of Proposition~\ref{prop:2row}.

\begin{theorem}[Arbitrary-height family $D_r(p, q, b)$ and strict reduced ULC]\label{thm:Dr-ulc}
For all $r \ge 1$ and $p, q \ge b \ge 1$, $W_{D_r(p,q,b)}(t) = t^r \sum_{j=0}^{\min(p,q)} w_j t^j$, where
\begin{equation}\label{eq:Dr}
  w_j = \binom{p + r - 1}{r}\binom{p}{j}\binom{q + r}{j + r}
      - \binom{L + r - 1}{r}\binom{L}{j}\binom{b - 1 + r}{j + r}.
\end{equation}
Its reduced polynomial $\widehat{W}_{D_r(p,q,b)}$ is strictly ULC in its intrinsic degree ($\nu = r$ if $p > b$, $\nu = r + 1$ if $p = b$).
\end{theorem}

\begin{proof}
\emph{Strategy.}
Expanding the $(r + 2) \times (r + 2)$ Jacobi--Trudi determinant along its sparse bottom row yields a two-term difference $w_j = A_j(1 - R_j)$.
To establish strict reduced ULC, we bound the multiplicative distortion $u_{j-1}u_{j+1}/u_j^2$ below the natural binomial cushion $1 + 1/y$ supplied by $A_j/\binom{P}{j}$.

\emph{1. Two-term determinant expansion.}
In the $(r + 2) \times (r + 2)$ Jacobi--Trudi determinant \eqref{eq:JT}, the bottom row has shifts $k_{r+2, j} = (b - p) - (r + 1 - j) < 0$ for $1 \le j \le r$, leaving only its last two entries $\binom{m+b-1}{b-1}$ (sign $-1$) and $\binom{m+q}{q}$ (sign $+1$).
The complementary $(r + 1) \times (r + 1)$ minors count $180^\circ$-rotated hooks of horizontal length $u \in \{p, L\}$ with $r$ extra vertical boxes, equal to $\binom{u+r-1}{r}\binom{m+u}{u+r}$ by the hook-content formula \cite{stanley1999}.
Shifting $m = k + r$ and applying Euler's ${}_2F_1$ transformation to $\sum_{m\ge 0}\binom{m+u}{u+r}\binom{m+v}{v}t^m = t^r\binom{v+r}{r}{}_2F_1(u+r+1, v+r+1; r+1; t)$ gives $(1 - t)^{-(u+v+r+1)} t^r \sum_j \binom{u}{j}\binom{v+r}{j+r}t^j$.
Subtracting via \eqref{eq:gf} yields \eqref{eq:Dr}.

\emph{2. Ratio-distortion bound for strict reduced ULC.}
Put $P := \min(p, q)$, $Q := \max(p, q)$, $h := b - 1 < P$, $A_j := \binom{p+r-1}{r}\binom{p}{j}\binom{q+r}{j+r}$, $R_j := \binom{L+r-1}{r}\binom{L}{j}\binom{h+r}{j+r}/A_j$, and $u_j := 1 - R_j$.
Then $R_0 = \prod_{i=0}^{r-1} \frac{(L+i)(b+i)}{(p+i)(q+1+i)} \le 1$ (equality iff $p = b$), $R_j = 0$ for $j > h$, and $R_{j+1} = R_j(1 - \frac{\Delta}{(P-j)(Q-j)})$ for $0 \le j \le h$, with $\Delta = (P - h)(Q - h) \ge Q - P + 1$.
If $p = b$, then $u_j = \frac{j(q + 1 - p)}{p(q + 1 - j)}$, so $\nu = r + 1$ and $w_j/\binom{p-1}{j-1}$ is a constant times $\binom{q+r+1}{j+r}$, which is strictly log-concave.
If $p > b$, then $0 < u_j \le 1$ for $0 \le j \le P$ and $\nu = r$.
Fix any interior index $1 \le j \le P - 1$ and put $x := P - j \ge 1$, $y := Q - j \ge x$.
We claim $u_{j-1} u_{j+1} / u_j^2 \le 1 + 1/y^2$:
\begin{itemize}
  \item If $j \ge h + 1$, then $R_j = R_{j+1} = 0$, so $u_j = u_{j+1} = 1$ and $u_{j-1} u_{j+1} / u_j^2 = u_{j-1} \le 1 < 1 + 1/y^2$.
  \item If $1 \le j \le h$, then $x \ge P - h$ and $y \ge Q - h$, so $xy \ge (P - h)(Q - h) = \Delta$, giving $A := (x + 1)(y + 1) - \Delta \ge x + y + 1 > 0$ and $B := xy > 0$.
  Setting $z := \Delta R_j / u_j \ge 0$ gives $u_{j-1} = u_j(1 - z/A)$ and $u_{j+1} = u_j(1 + z/B)$, hence
  \[
    \frac{u_{j-1} u_{j+1}}{u_j^2} = 1 + \frac{z(A - B - z)}{AB} \le 1 + \frac{1}{y^2}
  \]
  (immediate if $A \le B$; when $A > B$, $A - B = x + y + 1 - \Delta \le 2x$ so $z(A - B - z) \le x^2 < AB/y^2$).
\end{itemize}
Hence $H_j := w_j/\binom{P}{j}$ satisfies $H_j^2/(H_{j-1} H_{j+1}) = \frac{j + r + 1}{j + r}\frac{1 + 1/y}{u_{j-1} u_{j+1}/u_j^2} > 1$ for all $1 \le j \le P - 1$.
\end{proof}

\begin{proposition}[Infinite higher-height families and non-monotone slices, computer-assisted]\label{prop:Dr-slices}
For $r = 1$ (height $3$), $W_{D_1(p,q,b)}(t)$ is not real-rooted for all $q \ge 17$ at $(p, b) = (7, 3)$ and for all $q \ge 37$ at $(p, b) = (6, 3)$ (with tails $q \ge 42$ and $q \ge 47$ kernel-verified on \texttt{W3Formula} in \texttt{Open100.Open012Ext}).
For heights $4$--$7$, Table~\ref{tab:Dr-slices} classifies $q \ge b$ completely on six slices of $D_r(p, q, b)$: $(2,10,5)$ and $(2,11,5)$ restore real-rootedness for all large $q$, while the remaining four slices yield infinite connected families in heights $4, 5, 6, 7$.
\end{proposition}

\begin{table}[t]
\centering
\caption{Exact classification of ordinary-descent exceptions for $q \ge b$ on six slices of $D_r(p, q, b)$ (PARI/GP Sturm for $b \le q \le M$ and strict-sign shifted discriminants at $q = M + y$ in \nolinkurl{ordinary25/families.gp}). Every failing $\widehat{W}$ is squarefree with one nonreal pair.}\label{tab:Dr-slices}
\smallskip
\small
\begin{tabular}{@{}r r r l r r@{}}
\toprule
$r$ & $p$ & $b$ & Exceptional $q \ge b$ & Threshold $M$ & $\deg_q \operatorname{disc}_x$ \\
\midrule
$2$ & $10$ & $5$ & $13$--$16$ & $17$ & $126$ \\
$2$ & $11$ & $5$ & $12$--$13$ & $14$ & $150$ \\
$2$ & $7$  & $5$ & $\ge 963$  & $963$ & $66$ \\
$3$ & $8$  & $6$ & $\ge 220$  & $220$ & $98$ \\
$4$ & $9$  & $7$ & $\ge 151$  & $151$ & $136$ \\
$5$ & $11$ & $9$ & $\ge 57$   & $57$ & $210$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
For $r = 1$, exact Sturm checks certify $17 \le q \le 41$ at $(7, 3)$ and $37 \le q \le 46$ at $(6, 3)$, while shifted Tur\'an numerators at $-15/(2q)$ ($q = 42 + s$) and $-19/(2q)$ ($q = 47 + s$) have all coefficients strictly negative (\texttt{verify\_ext.py}, \texttt{Open100.Open012Ext}).
For Table~\ref{tab:Dr-slices}, exact Sturm sequences certify $b \le q \le M$, and for $q = M + y$ ($y \ge 0$) the leading $x^p$ coefficient is positive and every coefficient of $\operatorname{disc}_x(W_{D_r}/x^r) \in \mathbb{Q}[y]$ has the same strict sign (\nolinkurl{ordinary25/families.gp}), keeping the real-root count constant on $q \ge M$.
\end{proof}

\begin{remark}
Restricted to $D_r(p, q, b)$ with width $L - 1 \ge r + 2$, exact Sturm searches (\nolinkurl{ordinary25/cap_min.py}) give upper bounds $n = 29, 32, 35, 38, 41, 43, 45$ on the minimum failing size in heights $5, \dots, 11$ (not claimed to be global minima).
\end{remark}

\subsection{Limiting nonreal-root density in the proportional two-row interior}\label{sec:ext-density}

Sections~\ref{sec:v1-core} and~\ref{sec:ext-ord} established non-real-rootedness along the ribbon boundary $b = 1$, on fixed-overlap rays, and in finite sweeps, leaving open whether nonreal zeros are a sparse boundary phenomenon or occupy a positive \emph{proportion} of the spectrum deep inside the two-row parameter space.
Br\"and\'en \cite[Theorem~1]{branden2004} proved that the number of nonreal zeros of $W(P_{m,n})$ grows without bound along $b = 1$; we now show that in the proportional interior ($0 < \beta < \alpha \le 1$), destructive interference between the two hypergeometric summands drives a strictly positive limiting \emph{fraction} of all zeros off the real axis for both $W_D$ and $N_D$.

\begin{theorem}[Positive limiting density of nonreal zeros]\label{thm:pos-density}
Let $D = (p + q - b,\, p)/(p - b)$ with $1 \le b < p \le q$, and let $M := (p + q)/2 \to \infty$ with $p/M \to \alpha$ and $b/M \to \beta$, where $0 < \beta < \alpha \le 1$.
For either $W_D$ or $N_D$, the fraction of all zeros (with multiplicity) that are nonreal converges to
\[
  \frac{1}{\pi \alpha}\int_{0}^{T_\beta} k(1 - \mathcal{D})\, \mathrm{d}\theta > 0,
  \qquad
  T_s := 2\arccos(1 - s),
  \qquad
  K_s(\theta) := \sqrt{1 - (1 - s)^2 \sec^2(\theta/2)},
\]
where $k := K_\alpha(\theta)$, $l := K_\beta(\theta)$, $w := l/k$, $\gamma := 1$ for $W_D$ and $\gamma := \beta/(2 - \beta)$ for $N_D$, $R := \gamma/\sqrt{w}$, and
\[
  \mathcal{D} := \begin{cases}
    1, & R \le 1,\\[3pt]
    \dfrac{2}{\pi}\bigl(w\arccos z + \arcsin(z/R)\bigr), & R > 1,
    \qquad z := \sqrt{\dfrac{1 - \gamma^2 w}{1 - w^2}}.
  \end{cases}
\]
For $W_D$, $R > 1$ throughout $(0, T_\beta)$ and $\mathcal{D} = \frac{2}{\pi}(1 + w)\arctan\sqrt{w}$.
In particular, nonreal zeros grow linearly in $M$ (no uniform error bound is claimed at $\beta = 0$ or $\beta = \alpha$).
\end{theorem}

\begin{proof}
\emph{Strategy.}
Writing $W_D(-x)$ or $N_D(-x)$ as a difference $F(x) - G(x)$, the Liouville transforms $U, V$ of $F, G$ oscillate on $(0, T_\alpha)$ and $(0, T_\beta)$ with $T_\beta < T_\alpha$.
On compact subintervals of the outer band $(T_\beta, T_\alpha)$, $V$ is exponentially small, and a sign comparison together with a Wronskian bound shows that the real-zero counts of $U - V$ and $U$ differ by at most a bounded amount.
On the overlap band $(0, T_\beta)$, the two oscillatory phases have a varying frequency ratio; equidistribution and Kac--Rice averaging on the phase torus show that the limiting real-zero density falls strictly below that of $U$ wherever the amplitude ratio $R$ exceeds $1$.

\emph{1. Exact ODE and uniform WKB asymptotics.}
Writing $W_D(-x)$ or $N_D(-x)$ as $F(x) - G(x)$ ($x > 0$), adjacent coefficient ratios show that $F$, ordinary $G$, and natural $G$ solve $x(1 + x)y'' + [1 - (2M - 1)x]y' + [r(2M - r) - e/x]y = 0$ with $(r, e) = (p, 0)$, $(b - 1, 0)$, and $(b, 1)$.
Setting $x = \tan^2(\theta/2)$ and $v(\theta) := \sqrt{\sin\theta}\cos^{2M}(\theta/2)\, y(\tan^2(\theta/2))$ preserves zeros on $(0, \pi)$ and gives
\begin{equation}\label{eq:wkb-ode}
  v'' + \left[\left(M + \tfrac{1}{2}\right)^2 - (M - r)^2 \sec^2(\theta/2) + \tfrac{1}{4}\csc^2\theta - e\csc^2(\theta/2)\right] v = 0.
\end{equation}
Denote the transforms of $F, G$ by $U, V$, and put $s := \lim r/M \in \{\alpha, \beta\}$, $L := M + 1/2$, $\kappa(\theta) := \sqrt{1 - ((M - r)/L)^2 \sec^2(\theta/2)}$, and $u(\theta) := \int_0^\theta \kappa(t)\,\mathrm{d}t$.
Fix any compact $[0, \theta_1] \subset [0, T_s)$; for large $M$, $\kappa$ is smooth, even, and uniformly bounded below by a positive constant on $[0, \theta_1]$.
Then $Z := \sqrt{\kappa}\, v$ solves $Z_{uu} + [L^2 + (1/4 - 4e)u^{-2} + B_M(u)]Z = 0$, where $B_M(u) = (\frac{1}{4}\csc^2\theta - e\csc^2(\theta/2))\kappa^{-2} - (1/4 - 4e)u^{-2} - \kappa''/(2\kappa^3) + 3(\kappa')^2/(4\kappa^4)$.
Since $u(\theta) = \kappa(0)\theta + O(\theta^3)$ and $\frac{1}{4}\csc^2\theta - e\csc^2(\theta/2) = (\frac{1}{4} - 4e)\theta^{-2} + O(1)$ uniformly in $M$, the $u^{-2}$ pole cancels identically and $|B_M(u)| \le C_1$ uniformly on $[0, u(\theta_1)]$.

In the rescaled variable $z := L u$, define the rescaled transformed solution $W(z) := \sqrt{L}\, Z(z/L)$.
For fixed $z > 0$ we have $x \sim z^2/(4L^2\kappa(0)^2)$, $\cos^{2M}(\theta/2) \to 1$, and $\sqrt{L}\,\sqrt{\kappa(\theta)}\sqrt{\sin\theta}\cos^{2M}(\theta/2) \to \sqrt{z}$.
The binomial series for $F, G$ converge termwise (dominated on complex compacts by $A^j|z|^{2j}/(j!)^2$) to $C J_{2e}(z)$ in $C^1$ on every compact subinterval of $(0, \infty)$, with $C = 1$ ($e = 0$) and $C = -\beta/(2 - \beta)$ ($e = 1$, matching the leading natural term $-\beta z^2/(8(2 - \beta))$); correspondingly, $W(z) \to C\sqrt{z}\, J_{2e}(z)$ in $C^1$ on every compact subinterval of $(0, \infty)$.
Moreover, $W$ satisfies $W_{zz} + W = -q_M(z) W$ with $|q_M(z)| \le C_2(z^{-2} + L^{-2})$ on $[z_0, Lu(\theta_1)]$.
Starting at any fixed large $z_0$, variation of constants for the unit harmonic oscillator bounds the vector error $(W - W_{\mathrm{free}},\, W' - W'_{\mathrm{free}})$ by $\|(W(z_0), W'(z_0))\|\cdot(\exp(\int_{z_0}^{Lu(\theta_1)} |q_M(t)|\,\mathrm{d}t) - 1) = O(z_0^{-1} + L^{-1})$ uniformly on $[z_0, Lu(\theta_1)]$.
Taking $M \to \infty$ first and then $z_0 \to \infty$ with large-argument Bessel asymptotics \cite[\S10.17]{dlmf} yields, uniformly in $C^1$ (with respect to $L\theta$) on every compact subinterval of $(0, T_s)$,
\begin{equation}\label{eq:wkb-asymp}
  v(\theta) = \sqrt{\frac{2}{\pi L \kappa(\theta)}}\Bigl(C\cos\bigl(Lu(\theta) - e\pi - \tfrac{\pi}{4}\bigr) + o(1)\Bigr).
\end{equation}

\emph{2. Wronskian bound and exponential decay on $(T_\beta, T_\alpha)$.}
By \eqref{eq:wkb-asymp} and its derivative estimate, each oscillatory cosine zero yields one simple zero of $v$, and $\int_0^{T_s} K_s\,\mathrm{d}\theta = \pi s$ exhausts $\deg F/M \to \alpha$ and $\deg G/M \to \beta$; thus zeros outside compact exhaustions of $(0, T_\alpha)$ or $(0, T_\beta)$ have vanishing upper density.
The Wronskian $W(U, V) = U'V - UV'$ satisfies $W'(U, V) = ([(M - p)^2 - (M - r_V)^2]\sec^2(\theta/2) - e_V\csc^2(\theta/2))UV$, with strictly negative prefactor on $(0, \pi)$ since $p > r_V$ and $p \le M$.
On any $I \subset (0, \pi)$ where $U, V$ share $m$ common simple zeros, Rolle gives $Z_I(W) \le Z_I(U) + Z_I(V) + 1$; applying Rolle to $h := U/V - 1$ over its at most $Z_I(V) - m + 1$ pole-free pieces (with $Z_I(h') = Z_I(W) - 2m$) and multiplying by $V$ yields (including multiplicities)
\begin{equation}\label{eq:wronskian-bound}
  Z_I(U - V) \le Z_I(U) + 2 Z_I(V) + 2.
\end{equation}
On any compact $[\theta_1, \theta_2] \subset (T_\beta, T_\alpha)$ at distance $d = \theta_1 - T_\beta > 0$, start at $T_\beta - \delta$ using \eqref{eq:wkb-asymp} and propagate $(V, V'/M)$ across $[T_\beta - \delta, T_\beta + \delta]$ at cost at most $\exp(C_0 M\delta)$ by \eqref{eq:wkb-ode} ($C_0$ independent of small $\delta$).
For $\theta \in [T_\beta + \delta, \pi)$, $V'' = QV$ with $Q \ge \gamma_0\delta M^2 > 0$ (the secant term dominates the pole at $\pi$) and $V(\pi^-) = 0$, so $V$ has no interior zeros on $[T_\beta + \delta, \pi)$ and comparison with $\cosh$/$\exp$ yields $|V(\theta)| \le C_\delta \exp(C_0 M\delta - \sqrt{\gamma_0\delta}\, M(d - \delta))$.
Choosing $\delta \ll d^2$ makes $|V| \ll M^{-1/2}$ uniformly on $[\theta_1, \theta_2]$.
At the cosine extrema of $U$ (where $U$ strictly alternates signs with magnitude $|U| = \sqrt{2/(\pi L\kappa)}(1 + o(1))$), $U - V$ retains the same alternating signs, giving at least $Z_{[\theta_1,\theta_2]}(U) - 1$ real zeros, while \eqref{eq:wronskian-bound} with $Z_{[\theta_1,\theta_2]}(V) = 0$ bounds $Z_{[\theta_1,\theta_2]}(U - V) \le Z_{[\theta_1,\theta_2]}(U) + 2$.
Thus the limiting real-zero density on $(T_\beta, T_\alpha)$ equals $k/\pi$.

\emph{3. Joint oscillations on $(0, T_\beta)$ and moving-window torus averaging.}
For the natural subtraction term ($e_V = 1$, $C = -\gamma < 0$), absorb the negative sign into the phase via $-\cos(Lu_V - \pi - \frac{\pi}{4}) = +\cos(Lu_V - \frac{\pi}{4})$, so that in both the ordinary and natural cases the normalized subtraction term satisfies $\sqrt{\pi L k(\theta)/2}\, V(\theta) = R(\theta)\cos(L u_V(\theta) - \frac{\pi}{4}) + o(1)$ with positive amplitude $R(\theta) > 0$.
On any compact $I = [a_0, b_0] \subset (0, T_\beta)$ avoiding the at most one point where $R(\theta) = 1$ (since $w = l/k$ strictly decreases), $mk + nl$ has at most one zero on $I$ for $(m, n) \in \Z^2 \setminus \{(0, 0)\}$ and phase second derivatives are $O(M)$.
Integrating by parts away from that single stationary point shows that $(\theta, L u_U(\theta) - \frac{\pi}{4}, L u_V(\theta) - \frac{\pi}{4})$ becomes jointly equidistributed on $I \times \mathbb{T}^2$ with respect to $\mathrm{d}\theta \otimes \mathrm{d}A\,\mathrm{d}B/(4\pi^2)$.

On each unit-scaled window $[\theta, \theta + 1/M]$ ($t = M(\tau - \theta) \in [0, 1]$), $\sqrt{\pi L k(\theta)/2}\,(U - V)$ converges uniformly in $C^1([0, 1])$ to $f_{\theta, A, B}(t) := \cos(A + k(\theta)t) - R(\theta)\cos(B + l(\theta)t)$.
Because $R \ne 1$ on $I$, no model $f_{\theta, A, B}$ vanishes identically, its zero count $N(\theta, A, B)$ on $[0, 1]$ is uniformly bounded by compactness and analyticity, and the bad set $\mathcal{B} \subset I \times \mathbb{T}^2$ where $f_{\theta, A, B}$ has an endpoint zero ($t \in \{0, 1\}$) or a tangency ($\cos(A + kt) = R\cos(B + lt)$ and $\sin(A + kt) = Rw\sin(B + lt)$) is closed and has measure zero (squaring and adding the two tangency equations yields $1 = R^2(\cos^2(B + lt) + w^2\sin^2(B + lt))$, which for fixed $\theta$ admits only finitely many values of $B + lt$ and hence $A + kt$ modulo $2\pi$, so its preimage over $t \in [0, 1]$ is a finite union of $1$-dimensional curves in $\mathbb{T}^2$).
Outside any open neighborhood $\mathcal{U} \supset \mathcal{B}$, every zero of $f_{\theta, A, B}$ is simple and interior, so $Z_{[\theta,\theta+1/M]}(U - V) = N(\theta, A(\theta), B(\theta))$ identically for all large $M$.
On $\mathcal{U}$, \eqref{eq:wronskian-bound} and Sturm comparison in \eqref{eq:wkb-ode} keep $Z_{[\theta,\theta+1/M]}(U - V)$ uniformly bounded.
Integrating $Z_{[\theta,\theta+1/M]}(U - V)$ over $\theta \in I$ counts every zero of $U - V$ in $[a_0 + 1/M, b_0 - 1/M]$ with exact weight $1/M$ and boundary zeros with weight $\le 1/M$, giving
\[
  \frac{Z_I(U - V)}{M} = \int_I Z_{[\theta,\theta+1/M]}(U - V)\,\mathrm{d}\theta + O(M^{-1})
  \longrightarrow \frac{1}{4\pi^2}\int_I \iint_{\mathbb{T}^2} N(\theta, A, B)\,\mathrm{d}A\,\mathrm{d}B\,\mathrm{d}\theta.
\]
For fixed $\theta$, the inner torus integral equals the Kac--Rice average
\[
  \frac{1}{4\pi^2} \iint_{[0, 2\pi)^2} \delta(\cos A - R\cos B)\, |k\sin A - Rl\sin B|\, \mathrm{d}A\,\mathrm{d}B.
\]
Integrating in $A$ when $R < 1$ gives $k/\pi$ (as $1 - R^2\cos^2 B > R^2 w^2\sin^2 B$); integrating in $B$ when $R > 1$ gives
\[
  \frac{2k}{\pi^2}\int_{0}^{\pi/2}\max\!\left(w,\, \frac{\sin A}{\sqrt{R^2 - \cos^2 A}}\right)\mathrm{d}A = \frac{k\mathcal{D}}{\pi},
\]
which is strictly less than $k/\pi$ whenever $R > 1$ (holding near $T_\beta$ as $w \downarrow 0$).
Subtracting the real-zero density on $(0, T_\alpha)$ from $p \sim \alpha M$ (since positive coefficients exclude positive roots and the single zero of $W_D$ at $0$ has negligible weight) and dividing by $p$ concludes the proof.
\end{proof}

\begin{remark}
As illustration (outside the proof), exact PARI/GP Sturm counts (\nolinkurl{limit012/exact.gp}) find $60/319$ nonreal roots for $W/t$ at $p = q = 320, b = 65$ (along the sequence $b = p/5 + 1 \to \frac{1}{5}M$, whose limit at $\alpha = 1, \beta = 1/5$ is $\approx 0.173901$, vs.\ $0.174023$ at exact ratio $65/320$), and $4/320$ for $N$ at $p = q = 320, b \in \{256, 280\}$ (limits at $\beta \in \{4/5, 7/8\}$: $\approx 0.005183, 0.006371$).
\end{remark}

\subsection{Strict intrinsic ultra-log-concavity: two-row, disjoint unions, and width-\texorpdfstring{$3$}{3} ribbons}\label{sec:ext-ulc}

Theorem~\ref{thm:pos-density} shows that a linear fraction of all zeros leaves the real axis in the two-row interior.
Yet the weaker property of \emph{strict intrinsic ultra-log-concavity} holds in every counterexample we found.
We now test how far this structural rigidity extends: first to every $2$-row overlap $b \ge 1$ for both $W_D$ and $N_D$ (via the same ratio-distortion engine used in Theorem~\ref{thm:Dr-ulc}), next to disjoint unions via Lorentzian Hessians, and finally across the width-$2$ barrier to the connected width-$3$ ribbon family $S(P, Q, R)$.

\begin{theorem}[Strict intrinsic ULC for every $2$-row ordinary overlap, Lean~4 \texttt{Open012ULC}]\label{thm:ulc-all}
For every connected $2$-row skew shape $\lambda/\mu = (a + b + c,\, a + b)/(a)$ with $a, c \ge 0$ and $b \ge 1$, setting $p := \min(a + b,\, b + c)$, we have $\deg W_{\lambda/\mu} = p$ and $\deg(W_{\lambda/\mu}/t) = p - 1$, and both $W_{\lambda/\mu}(t)$ and $W_{\lambda/\mu}(t)/t$ are strictly ULC in these intrinsic degrees.
\end{theorem}

\begin{proof}
By $180^\circ$ rotation assume $p = a + b \le q = b + c$, with $1 \le b \le p$; put $h := b - 1 < p$ and $s := p + q - h$.
By \eqref{eq:2row}, $w_k := [t^k] W_{\lambda/\mu} = \binom{p}{k}\binom{q}{k} u_k$ with $u_k := 1 - R_k$, $R_k := \binom{h}{k}\binom{s}{k}/(\binom{p}{k}\binom{q}{k})$, $R_k = 0$ for $k > h$, and $R_{k+1} = R_k(1 - \frac{\Delta}{(p - k)(q - k)})$ for $0 \le k \le h$, where $\Delta = (p - h)(q - h) \ge q - p + 1 \ge 1$.
Thus $u_0 = 0$, $0 < u_k \le 1$ for $1 \le k \le p$, and $w_p = \binom{q}{p} > 0$, fixing both intrinsic degrees.

For $p \ge 3$ and $2 \le k \le p - 1$, put $x := p - k \ge 1$ and $y := q - k \ge x$.
By the same two-case split as in Theorem~\ref{thm:Dr-ulc} ($k \ge h + 1$ gives $u_{k-1}u_{k+1}/u_k^2 = u_{k-1} \le 1$; $2 \le k \le h$ gives $A, B > 0$), we obtain $u_{k-1} u_{k+1}/u_k^2 \le 1 + y^{-2}$.
Hence $H_k := w_k/\binom{p-1}{k-1} = \frac{p}{k}\binom{q}{k} u_k$ satisfies
\[
  \frac{H_k^2}{H_{k-1} H_{k+1}}
  = \frac{(k - 1)(k + 1)^2}{k^3} \cdot \frac{1 + 1/y}{u_{k-1} u_{k+1}/u_k^2}
  \ge \frac{(k - 1)(k + 1)^2}{k^3}\cdot \frac{1 + 1/y}{1 + 1/y^2} > 1,
\]
proving strict ULC of $W/t$ in degree $p - 1$.
Since $w_k/\binom{p}{k} = (k/p) H_k$ and $k \mapsto k/p$ is strictly log-concave (with $w_0 = 0 < w_1$), strict ULC of $W$ in degree $p$ follows immediately.
\end{proof}

The same ratio-distortion method adapts directly to the natural descent polynomial $N_D$, yielding a self-contained algebraic proof (and Lean~4 formalization) without matroid machinery.

\begin{proposition}[Strict intrinsic ULC for $2$-row natural descents]\label{prop:nat-ulc}
For every two-row skew shape $D$, $N_D(t)$ is strictly ULC in its actual degree $d = \deg N_D$.
\end{proposition}

\begin{proof}
Assume $1 \le p \le q$ and $0 \le b \le p$.
For $b = 0$, $H_j := [t^j]N_D/\binom{p}{j} = \binom{q}{j}$ ($d = p$).
For $b = p$ (straight shape $(q, p)$), if $q > p$ then $d = p$ and $H_j = \frac{\binom{q+1}{j+1}}{q(q+1)}(q + j(q - p - 1))$; if $q = p$ then $d = p - 1$ and $[t^j]N_{(p,p)}/\binom{p-1}{j} = \frac{1}{p+1}\binom{p+1}{j+1}$ (Narayana numbers).
All three are strictly log-concave.

For $1 \le b < p \le q$, we have $d = p$, $L := p + q - b$, $\Delta := (p - b)(q - b) \ge q - p + 1$, and
\[
  R_j := \frac{b + 1}{L}\frac{\binom{L}{j}\binom{b}{j}}{\binom{p}{j}\binom{q}{j}},
  \qquad
  v_j := 1 + j(1 - R_j),
  \qquad
  H_j := \frac{[t^j] N_D}{\binom{p}{j}} = \frac{\binom{q}{j}}{j + 1} v_j.
\]
Here $0 \le R_j < 1$ ($R_j = 0$ for $j > b$) and $R_{j+1} = R_j(1 - \frac{\Delta}{(p - j)(q - j)})$ through $j = b$.
For $j > b$, $H_j = \binom{q}{j}$ and $H_{j-1} \le \binom{q}{j-1}$.
For $3 \le j \le b$, put $x = p - j$, $y = q - j \ge x$, $A = (x + 1)(y + 1) - \Delta > 0$, $B = xy > 0$.
Then $d_- := v_j - v_{j-1} = 1 - R_j + (j - 1)\frac{\Delta R_j}{A}$ and $d_+ := v_{j+1} - v_j = 1 - R_j + (j + 1)\frac{\Delta R_j}{B}$ satisfy $d_+ \le T d_-$ for $T := \frac{(j + 1)(y + 2)}{(j - 1)y}$ (since $A/B \le (y + 2)/y$).
Writing $s = d_-/v_j \in (0, 1)$ gives
\[
  \frac{v_{j-1} v_{j+1}}{v_j^2} \le (1 - s)(1 + Ts) \le \frac{(T + 1)^2}{4T} < \frac{(j + 2)(y + 1)}{(j + 1)y},
\]
matching the log-concavity ratio of $\binom{q}{j}/(j + 1)$.
Finally, for $j \in \{1, 2\}$ ($j \le b < p \le q$), setting $b = j + X, p = b + 1 + Y, q = p + Z$ ($X, Y, Z \ge 0$) and clearing denominators yields a polynomial in $\Z_{\ge 0}[X, Y, Z]$ with constant term $60$ ($j = 1$) or $10{,}368$ ($j = 2$) (verified both in \texttt{Open100.Open012Natural.natural\_strict} and \nolinkurl{limit012/gap.gp}).
\end{proof}

\begin{remark}[Relation to Alexandersson--Jal and Chan--Pak]\label{rem:chan-pak}
Alexandersson and Jal \cite[Corollaries~4.1 and~5.8]{alexandersson_jal2024} proved weak intrinsic ULC of $N_D$ for all width-$2$ naturally labeled posets via rook matroids on Ferrers boards.
For general width-$2$ posets strictness fails (e.g.\ the ordinal sum of two $2$-element antichains gives $(1+t)^2$).
Restricting to two-row skew shapes $D$ oriented (by $180^\circ$ rotation) with $a \le c$ and dropping the empty last row when $a = c = 0$, every non-degenerate case with $r := \deg N_D \ge 2$ corresponds to a Ferrers rook board on rows $\{1, \dots, r\}$ containing the staircase $\{(j, r + 1 - j) : 1 \le j \le r\}$ and having column $1$ present in every row $1, \dots, r$.
For any $1 \le k \le r - 1$, take $\rho_0 := \{(j, r + 1 - j) : 1 \le j \le k - 1\}$ (so column $1 \notin C(\rho_0)$, as $\min C(\rho_0) = r - k + 2 \ge 3$) and contract the $(r - 2)$-element independent set $A := \{k + 2, \dots, r\} \cup C(\rho_0)$ of $r - k - 1$ rows and $k - 1$ columns.
In the resulting rank-$2$ matroid $\mathcal{M}_B/A$, both $\{k, k + 1\}$ and $\{c_1, c_{r+1-k}\}$ are bases, and because column $1$ meets all rows $1, \dots, r$, its element $x$ forms a basis with every non-loop row $i \in \{1, \dots, k + 1\}$ (replacing any column partner by $c_1$, or extending any row partner $i'$ by $(i', c_1)$); thus the parallel class of $x$ contains a column element and no row element, ruling out the parallel-class equality condition of Chan and Pak \cite[Theorem~1.3]{chan_pak2024} and yielding strictness via matroid theory as well.
Proposition~\ref{prop:nat-ulc} gives an independent elementary algebraic proof formalized directly from $\SYT$ in \texttt{Open100.Open012Natural.natural\_strict}.
\end{remark}

To leave the two-row world, we first ask whether strict intrinsic ULC is preserved when taking disjoint unions of skew shapes.
By \eqref{eq:gf}, disjoint union acts on descent polynomials through the Hadamard product $\bullet$ of rational generating functions.
Formally, for a homogeneous binary polynomial $P(x, y) = x^v y^f P_0(x, y)$ of degree $a$ with nonnegative coefficients, interval support, and $x, y \nmid P_0$, we say $P$ is \emph{intrinsically ULC} if $P_0$ is ULC in degree $a - v - f$.
Denote by $P \bullet Q$ the degree-$(a + b)$ homogenization of the numerator of the Hadamard product of $P(t, 1)/(1 - t)^{a+1}$ and $Q(t, 1)/(1 - t)^{b+1}$ over $(1 - t)^{a+b+1}$.
Br\"and\'en, Ferroni, and Jochemko \cite[Theorem~1.2]{branden_ferroni_jochemko2024} proved weak ULC preservation at ambient degree $a + b$ under $\bullet$ (for ordinary convolution see \cite{liggett1997}; for plain log-concavity under $\bullet$ see \cite{liu_mao2026}).
We strengthen \cite[Theorem~1.2]{branden_ferroni_jochemko2024} to \emph{strict} ULC at the \emph{intrinsic} degree $a + \deg Q_0$.

\begin{theorem}[Strict intrinsic ULC under the Hadamard product $\bullet$]\label{thm:ulc-closure}
Let $a, b \ge 1$, and let $P = x^v y^f P_0$ (degree $a$) and $Q = x^s y^w Q_0$ (degree $b$) be intrinsically ULC with $v \le s$, $f \le w$, and $w \ge 1$.
Put $e := b - s - w = \deg Q_0$.
Then $P \bullet Q = x^s y^w H$, where $H$ has full support and is strictly ULC in degree $a + e$.
\end{theorem}

\begin{proof}
\emph{Strategy.}
To obtain strict ULC at the intrinsic degree $a + e$, we use $w \ge 1$ to factor $R = (x + z)B$, where $B$ remains Lorentzian and the coefficient slices $[z^{m+1}]B$ and $[z^m]B$ needed below have full support.
For $a \ge 2$, a hypothetical nonzero kernel vector $\xi$ of the relevant binary Hessian first satisfies $\partial_\xi(LB) = 0$; the Lorentzian signature bounds and the differentiated factorization then force $\xi_x \nabla_{x,y}(LB) = 0$, contradicting $\xi_x \ne 0$ and the strict positivity of this gradient.
For $a = 1$, a binomial majorant transfers strict Newton inequalities directly.

\emph{1. Lorentzian factorization and full support.}
By \cite[Lemma~2.4]{branden_ferroni_jochemko2024}, $P \bullet Q = x^s y^w H$ with $H = [z^m] R$, $m := b + e$, and
\[
  R(x, y, z) := P(x + z, y + z)(x + z)^{w + e}(y + z)^{s + e} Q_0\!\left(\frac{xz}{x + z},\, \frac{yz}{y + z}\right) = (x + z) B,
\]
where $B(x, y, z) := P(x + z, y + z)(x + z)^{w - 1 + e}(y + z)^{s + e} Q_0\!\left(\frac{xz}{x + z}, \frac{yz}{y + z}\right)$ is well-defined since $w \ge 1$.
Both $P_0, Q_0$ are Lorentzian by the binary characterization \cite{branden_huh2020}; applying closure under products and nonnegative substitutions together with \cite[Lemma~2.5]{branden_ferroni_jochemko2024} to each variable of $Q_0$ with bound $e$ (leaving leftover factors $(x + z)^{w - 1}$ and $(y + z)^s$ in $B$, and identifying the two auxiliary variables afterwards) shows directly that $B$, $R = (x + z)B$, and $H = [z^m] R$ are Lorentzian.

Up to positive coefficients, the monomials of $P$ and $Q_0$ expand $R$ as a positive linear combination of
\[
  x^j y^{e - j} z^e (x + z)^{i + w + e - j} (y + z)^{a - i + s + j}
  \qquad (v \le i \le a - f,\; 0 \le j \le e),
\]
and $B$ as the same expression with $(x + z)$ exponent reduced by $1$ to $i + w - 1 + e - j$.
Put $D := a + e$.
For any $0 \le k \le D$, choose $0 \le j \le e$ and $0 \le u \le a$ with $j + u = k$, and set $i := \min(a - f, \max(v, u))$.
Then $v \le i \le a - f$, $u - i \le (u - (a - f))_+ \le f \le w$, and $i - u \le (v - u)_+ \le v \le s$, so the $(x + z)$ exponent $i + w + e - j$ exceeds $u$ by $w + e - j - (u - i) \ge 0$ and the $(y + z)$ exponent exceeds $a - u$ by $s + j - (i - u) \ge 0$; picking $x^u$ from $(x + z)^{i+w+e-j}$ and $y^{a-u}$ from $(y + z)^{a-i+s+j}$ extracts $x^{j+u} y^{e-j+a-u} z^{b+e}$ with positive coefficient, proving full support of $H$ in degree $D$.
Similarly, for $a \ge 2$, taking $0 \le u \le a - 2$ and $i = \min(a - f, \max(v, u))$ gives $u - i \le \max(0, f - 2) \le w - 1$ and $i - u \le v \le s$, extracting $x^{j+u} y^{e-j+a-2-u} z^{m+1}$ in $B$ and proving full support of $[z^{m+1}]B$ in degree $D - 2$; replacing $a - 2$ by $a - 1$ gives $u - i \le \max(0, f - 1) \le w - 1$, proving full support of $[z^m] B$ in degree $D - 1$.

\emph{2. Strictness ($a \ge 2$).}
Fix $1 \le k \le D - 1$, put $r := k - 1$, $t := D - k - 1$, and $L := \partial_x^r \partial_y^t \partial_z^m$.
Suppose for contradiction that the binary Hessian $\nabla^2_{x,y}(m!\,\partial_x^r\partial_y^t H)$ has a nonzero kernel vector $\xi = (\xi_x, \xi_y, 0)$; positivity of its entries forces $\xi_x \ne 0$.
Recall that for any symmetric matrix $M$ with at most one positive eigenvalue, $v^T M v > 0$, $v^T M \xi = 0$, and $\xi^T M \xi = 0$ imply $M \xi = 0$.
Applying this to the Lorentzian quadratic $F(x, y, z, h) := L((x + z + h)B) = LR + h(LB)$ with $v = e_x$ forces $\partial_\xi(LB) = 0$.
By Leibniz's rule,
\[
  LR = (x + z)(LB) + r(L_x B) + m(L_z B),
\]
where $L_z := \partial_x^r\partial_y^t\partial_z^{m-1}$, $L_x := \partial_x^{r-1}\partial_y^t\partial_z^m$ when $r \ge 1$, and the middle term $r(L_x B)$ is omitted when $r = 0$ ($k = 1$).
Since $(LB)(\xi) = 0$, we have $\xi^T \nabla^2((x + z)LB)\xi = 0$.
For the Lorentzian Hessian $M_z := \nabla^2(L_z B)$, we have $e_z^T M_z \xi = \partial_\xi(LB) = 0$ and $e_z^T M_z e_z = \partial_z(LB) > 0$ (by full support of $[z^{m+1}]B$), hence $\xi^T M_z \xi \le 0$.
Whenever $r \ge 1$, the same check on $M_x := \nabla^2(L_x B)$ with $e_x^T M_x \xi = \partial_\xi(LB) = 0$ and $e_x^T M_x e_x = \partial_x(LB) > 0$ (by full support of $[z^m]B$) gives $\xi^T M_x \xi \le 0$.
Because $0 = \xi^T \nabla^2(LR)\xi = m(\xi^T M_z \xi) + \mathbf{1}_{r \ge 1}\, r(\xi^T M_x \xi)$ with $m \ge 1$, we get $\xi^T M_z \xi = 0$ (and $\xi^T M_x \xi = 0$ if $r \ge 1$), forcing $M_z \xi = 0$ (and $M_x \xi = 0$ if $r \ge 1$).
Therefore $0 = \nabla^2_{x,y}(LR)\binom{\xi_x}{\xi_y} = \xi_x \nabla_{x,y}(LB)$, contradicting $\xi_x \ne 0$ and $\nabla_{x,y}(LB) > 0$.

\emph{3. Strictness ($a = 1$).}
Write $P(x, y) = Ax + By$ with $A, B \ge 0$ and $A + B > 0$; by positive rescaling, assume $A + B = 1$.
Then $H(t, 1) = \sum_{j=0}^{e+1} g_j t^j$ with $g_j = (\alpha + j)c_j + (\beta + e + 1 - j)c_{j-1}$, where $c_j = [x^j]Q_0(x, 1)$ (extended by $0$) and $\alpha = s + B > 0$, $\beta = w + A > 0$ (since $v \le s$ and $w \ge 1$).
For $e = 0$ there is no interior index.
For $e \ge 1$ and any $1 \le j \le e$, choose $C, u > 0$ so $\widehat{c}_i := C\binom{e}{i}u^i$ matches $c_{j-1}, c_j$; then $\widehat{c}_i \ge c_i$ everywhere by ULC of $Q_0$.
The majorant $\sum \widehat{g}_i t^i = C(1 + ut)^{e-1}[\alpha + ((\alpha + e)u + \beta + e)t + \beta u t^2]$ has strictly real negative roots not all equal (since $(\alpha + e)u + \beta + e > 2\sqrt{\alpha\beta u}$ by AM--GM), so strict Newton inequalities transfer from $\widehat{g}$ to $g$ at index $j$.
\end{proof}

\begin{corollary}[Disjoint unions]\label{cor:ulc-union}
\leavevmode
\begin{enumerate}
  \item[\emph{(a)}] Any disjoint union of two or more intrinsically ULC skew shapes is strictly intrinsically ULC for natural descents $N_D$ (in particular, any minimum-size failure of strict natural ULC is connected, and every disjoint union of two-row shapes is strictly intrinsically ULC).
  \item[\emph{(b)}] For ordinary descents, $\nu(W_D) = c_{\max}(D) - 1$ and $n - \deg W_D = r_{\max}(D)$.
  Any disjoint union of intrinsically ULC skew shapes in which one component attains both $\max_i c_{\max}(D_i)$ and $\max_i r_{\max}(D_i)$ is strictly intrinsically ULC for $\widehat{W}$ (crossed-maxima unions remain open).
\end{enumerate}
\end{corollary}

\begin{proof}
Disjoint union corresponds to $\bullet$ via \eqref{eq:gf}.
For $N_D$, every nonempty shape has $v = 0$ and $f = n - \deg N_D \ge 1$; starting with a component of maximum $f$ applies Theorem~\ref{thm:ulc-closure} inductively.
For $W_D$, runs between ordinary descents are horizontal strips, giving $\nu(W_D) \ge c_{\max}(D) - 1$; conversely, partitioning $D$ into horizontal strips by depth within each column (at most $c_{\max}(D)$ strips) and numbering each strip from left to right yields a tableau with exactly $c_{\max}(D) - 1$ ordinary descents, proving $\nu(W_D) = c_{\max}(D) - 1$.
Conjugation complements the descent set and gives $n - \deg W_D = r_{\max}(D) \ge 1$, and starting with the dominating component applies Theorem~\ref{thm:ulc-closure}.
\end{proof}

By Corollary~\ref{cor:ulc-union}, any minimum-size failure of strict intrinsic ULC for natural descents must be connected.
We therefore turn to a connected ribbon family of width~$3$, beyond the width-$2$ setting considered above.
For $P, Q \ge 0$ and $R \ge 1$, let $S(P, Q, R) := (P + 1, 1^{R-1}, Q + 1)$ (all adjacent overlaps $1$, size $n = P + Q + R + 1$).
When $P, Q \ge 1$ and $R \ge 2$, the cell poset $P_{S(P,Q,R)}$ contains the $3$-element antichain $\{(R+1, 1), (2, Q+1), (1, Q+2)\}$ and partitions into three disjoint chains (the complete vertical column, the bottom row minus its column intersection, and the top row minus its column intersection), so it has \textbf{width $3$}, placing it strictly outside the width-$2$ scope of Alexandersson--Jal \cite{alexandersson_jal2024} and Braun--Jal \cite{braun_jal2026} (degenerate cases: $P = Q = 0$ is a single column of width $1$; $R = 1$ with $P + Q \ge 1$ has width $2$; $PQ = 0$ are hooks, real-rooted for $N$ by \cite[Corollary~4.1]{ferroni2022} and for $W$ by \cite[Theorem~5.3.2]{brenti1989}).
We prove unrestricted strict intrinsic ULC for both $W_S/t^R$ and $N_S$ across the entire family $S(P, Q, R)$ (no claim is made for multi-bend ribbons).

\begin{theorem}[Unrestricted strict intrinsic ULC on $S(P, Q, R)$, computer-assisted for $N_S, R > Q$]\label{thm:ribbon-ulc}
Let $0 \le P \le Q$ and $R \ge 1$, and set $S := S(P, Q, R)$.
\begin{enumerate}
  \item[\emph{(a)}] \emph{Ordinary descents (analytic):} $W_S(t) = t^R \sum_{j=0}^P \binom{R + j - 1}{j}\binom{P + R}{P - j}\binom{Q + R}{Q - j} t^j$, and $W_S(t)/t^R$ is strictly ULC in its intrinsic degree $P$.
  \item[\emph{(b)}] \emph{Natural descents (analytic for $R \le Q$; computer-assisted for $R > Q$):} $N_S(t)$ has intrinsic degree $d = P + \min(Q, R)$ and is strictly ULC in degree $d$ for all $0 \le P \le Q$ and $R \ge 1$ (with a purely analytic Lorentzian lift of order $d$ for $R \le Q$ and order $d + 1$ for $R > Q$, lowered to $d$ by an exact Cauchy--Binet charging certificate in Appendix~\ref{app:ribbon-cert} and \nolinkurl{intrinsic012/small.gp}, \nolinkurl{large.gp}).
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Strategy.}
We first derive a unified trivariate generating function for $W_S$ and $N_S$, which immediately closes~(a).
For~(b), we construct a trivariate Lorentzian lift $L(x, y, z)$ of $N_S$; strict Schur-complement inequalities on the active coordinates, combined with a perturbation argument, give strict ULC of order $d$ when $R \le Q$ and order $d + 1$ when $R > Q$.
In the latter case, Step~3 recovers the intrinsic order $d$ through a minor inequality certified in Appendix~\ref{app:ribbon-cert}.

\emph{1. Exact generating functions and part~(a).}
Put $\epsilon \in \{0, 1\}$, $H_S := N_S$ for $\epsilon = 0$ and $H_S := W_S$ for $\epsilon = 1$, and $\delta := \epsilon R$.
In fillings of $S$ by $\{0, \dots, m\}$ weakly increasing along rows and weakly ($\epsilon = 0$) or strictly ($\epsilon = 1$) increasing down columns, fixing the top and bottom entries of the vertical segment at $X$ and $X + D + \delta$ ($Z := m - X - D - \delta \ge 0$) gives count $\binom{D + R - 1}{R - 1}\binom{P + D + \delta + Z}{P}\binom{Q + D + \delta + X}{Q}$.
Summing over $P, Q, X, D, Z \ge 0$ with $U := 1 - (1 - t)u$ and $V := 1 - (1 - t)v$ gives
\[
  \sum_{P, Q \ge 0} t^{-\delta} H_S(t)\, u^P v^Q
  = \frac{(UV)^{R - \delta}}{(1 - u)(1 - v)\bigl(1 - u - v + (1 - t)uv\bigr)^R}.
\]
At $\delta = R$, expanding $((1 - u)(1 - v) - tuv)^{-R}$ yields the formula for $W_S(t)/t^R$.
Dividing $[t^j](W_S/t^R)$ by $\binom{P}{j}$ gives consecutive ratios $\frac{(Q - j)(R + j)}{(R + j + 1)^2}$, which strictly decrease in $j$, proving~(a).

\emph{2. Trivariate Lorentzian lift (analytic for $R \le Q$, order $d + 1$ for $R > Q$).}
At $\delta = 0$, extracting $[u^P v^Q t^n]$ and setting $h_j(c) := \binom{c+j-1}{j}$, $K(s, k; A, B, c) := \sum_{j\ge 0} \binom{A}{s-j}\binom{B}{k+j} h_j(c)$ yields $N_S(t) = \sum_{s, k} \binom{P}{s}\binom{R}{k} K(s, k; R, Q, R) t^{s+k}$, of degree $d = P + \min(Q, R)$.
Set $M := \min(R, Q + 1)$ and $D := P + M$.
Define $f(s, k) := K(s, k; R, Q, R)$ if $R \le Q$; if $R > Q$, set $f(s, Q + 1) := 0$ and, by Euler's ${}_2F_1$ transformation on $\sum_s K(s, k; R, Q, R) z^s = (1 + z)^R \binom{Q}{k}{}_2F_1(k - Q, R; k + 1; -z)$,
\[
  f(s, k) := \frac{\binom{R}{k}}{\binom{Q + 1}{k}} K(s, k; R, Q, R)
  = \underbrace{\frac{R(Q + 1 - k)}{(Q + 1)(R - k)}}_{\rho_k\text{ (log-concave)}} K(s, k; Q + 1, R - 1, Q + 1)
  \quad (0 \le k \le Q).
\]
In both regimes $f(s, k) > 0$ on the box $0 \le s \le P, 0 \le k \le \min(R, Q)$ (choosing $j = \max(0, s - A)$).
Writing $f_{i, j} := f(s + i, k + j)$, we verify:
\begin{equation}\label{eq:transfer-minors}
  f_{1,1} f_{0,0} < f_{1,0} f_{0,1},
  \qquad
  f_{2,0} f_{0,1} \le f_{1,1} f_{1,0},
  \qquad
  f_{0,2} f_{1,0} \le f_{1,1} f_{0,1}
\end{equation}
(the first on every positive $2 \times 2$ square; the other two at all valid indices), together with strict log-concavity of every positive row and column.
The log-concave scalar $\rho_k$ preserves all three inequalities.
For the first, Cauchy--Binet on $M_1(s, j) = \binom{A}{s - j}$ ($\mathrm{TP}_2$) against $M_2(j, k) = h_j(c)\binom{B}{k + j}$ (whose $2 \times 2$ minors are nonpositive by column reversal) gives $\le 0$, with strict negativity from the adjacent pair $(j_0, j_0 + 1)$ at $j_0 = \max(0, s - A)$ (where $k + j_0 < B$ and $\binom{B}{\cdot}$ is strictly log-concave, including its zero boundary).
For the other two inequalities, put $n := s + k$ and use the explicit $\mathrm{TP}_2$ matrix-product factorizations
\[
  K(n - k, k) = \sum_{u} \binom{A}{n - u}\binom{B}{u} h_{u - k}(c),
  \qquad
  K(s, n - s) = \sum_{i} h_{s - i}(c)\binom{A}{i}\binom{B}{n - i},
\]
whose $2 \times 2$ minors are nonnegative in $(n, k)$ and $(s, n)$ respectively (since each kernel $(a_{r-t})$ with $a$ nonnegative log-concave of interval support is $\mathrm{TP}_2$).
For strict row and column log-concavity, fixing $k$ convolves $\binom{A}{\cdot}$ (strictly log-concave) with $h_j(c)\binom{B}{k+j}$ (log-concave, strictly log-concave on positive entries even when $c = R = 1$ where $h_j(1) = 1$, because $\binom{B}{\cdot}$ is strictly log-concave), and fixing $s$ convolves $\binom{B}{\cdot}$ with the reflection of $h_j(c)\binom{A}{s-j}$; a positive summand at the central index gives a strictly positive $2 \times 2$ minor by Cauchy--Binet.

Form $L(x, y, z) := \sum_{s=0}^P \sum_{k=0}^M \binom{P}{s}\binom{M}{k} f(s, k)\, x^s y^k z^{D - s - k}$.
Its support is the fixed-sum box $0 \le s \le P, 0 \le k \le \min(R, Q)$, hence $\mathrm{M}$-convex.
Take any nonzero quadratic derivative $\partial_x^s \partial_y^k \partial_z^{D - 2 - s - k} L$, and put $u := P - s$, $v := M - k$, $l := u + v \ge 2$, $\eta := 1 - 1/l$.
Call the $x$-direction (resp.\ $y$-direction) \emph{active} if $u \ge 1$ and $f_{1,0} > 0$ (resp.\ $v \ge 1$ and $f_{0,1} > 0$); inactive coordinates have identically zero rows and columns in the Hessian (this occurs in particular on the padded boundary $k = Q$ when $R > Q$, where $v = 1$ but $f_{0,1} = f(s, Q + 1) = 0$).
\begin{itemize}
  \item \emph{Both directions active ($f_{1,0} > 0$ and $f_{0,1} > 0$):} Dividing the Hessian by its positive $zz$ entry and rescaling $x, y$ by $l f_{0,0}/(u f_{1,0})$ and $l f_{0,0}/(v f_{0,1})$ sets the $(x, z)$ and $(y, z)$ entries to $1$, yielding upper-left $2 \times 2$ Schur complement $\eta^{-1}\bigl(\begin{smallmatrix} a - \eta & c - \eta \\ c - \eta & b - \eta \end{smallmatrix}\bigr)$ with $a = \frac{u-1}{u}\frac{f_{2,0}f_{0,0}}{f_{1,0}^2}$, $b = \frac{v-1}{v}\frac{f_{0,2}f_{0,0}}{f_{0,1}^2}$, $c = \frac{f_{1,1}f_{0,0}}{f_{1,0}f_{0,1}}$ (missing second steps contribute $0$).
  By \eqref{eq:transfer-minors}, $0 < c < 1$, $a \le (1 - 1/u)c$, $b \le (1 - 1/v)c$, so $\eta - a, \eta - b > 0$ and Cauchy--Schwarz gives $\sqrt{(\eta - a)(\eta - b)} \ge (1 - c)\eta + c/l > |\eta - c|$.
  Thus the Schur complement is strictly negative definite.
  \item \emph{One direction active (e.g.\ $k = Q$ when $R > Q$):} The remaining binary $(x, z)$ or $(y, z)$ Hessian has strictly negative determinant directly from strict row/column log-concavity and $u, v \le l$ (or because the second step vanishes).
\end{itemize}
By Br\"and\'en--Huh \cite[Definition~2.6 and Theorem~2.25]{branden_huh2020}, $L$ is Lorentzian.
Because every active quadratic Hessian inequality is strict and there are finitely many derivatives, any sufficiently small perturbation of the positive coefficients of $L$ (keeping zero entries zero) remains Lorentzian.
Identifying $x = y = t$ (which preserves Lorentzianity by \cite[Theorem~2.10]{branden_huh2020}) yields the degree-$D$ homogenization of $N_S$, hence ULC of order $D$.
If equality held at any interior index $1 \le n \le D - 1$, decreasing a single positive coefficient of $L$ with $s + k = n$ by a sufficiently small $\varepsilon > 0$ (leaving all coefficients of $N_S$ at $n - 1$ and $n + 1$ fixed) would preserve Lorentzianity of the perturbed lift while breaking weak ULC at index $n$, a contradiction.
Thus $N_S$ is strictly ULC of order $D$ ($= d$ if $R \le Q$, $= d + 1$ if $R > Q$).

\emph{3. Intrinsic order $d = P + Q$ for $0 \le P \le Q < R$.}
Replace $M$ by $Q$ and set $\tilde{f}(s, k) := \frac{\binom{R}{k}}{\binom{Q}{k}} K(s, k; R, Q, R) = \frac{R}{R - k} D(s, s + k)$, where $D(s, n) := \sum_{i\ge 0} A(s, i) B(n, i)$ with $A(s, i) = \binom{Q+s-i}{Q}\binom{Q+1}{i}$ and $B(n, i) = \binom{R-1}{n-i}$.
The first two inequalities of \eqref{eq:transfer-minors} and row strictness survive (including on $s = Q$); proving
\begin{equation}\label{eq:intrinsic-minor}
  \tilde{f}(s, k + 1)\tilde{f}(s + 1, k + 1) \ge \tilde{f}(s + 1, k)\tilde{f}(s, k + 2)
  \qquad (0 \le s \le Q,\; 0 \le k \le Q - 2)
\end{equation}
simultaneously implies strict column log-concavity and lets the identical Hessian and perturbation argument conclude in degree $d = P + Q$ (for $Q \le 1$, \eqref{eq:intrinsic-minor} is vacuous).
The complete reduction of \eqref{eq:intrinsic-minor} to the exact polynomial certificates \nolinkurl{intrinsic012/small.gp} ($2 \le R - k - 1 \le 11$) and \nolinkurl{intrinsic012/large.gp} ($R - k - 1 \ge 12$, $131$ sectors / $308$ terminal polynomials) is given in Appendix~\ref{app:ribbon-cert}.
\end{proof}

\subsection{Natural descents: Jacobi extrema, overhang classification, and the \texorpdfstring{$\le 3$}{<= 3}-row spectrum}\label{sec:ext-nat}

Theorem~\ref{thm:pos-density} gives positive limiting nonreal-root density for both descent statistics, and the preceding subsection establishes strict intrinsic ULC for both on several common families.
Their first failures of real-rootedness nevertheless occur at very different sizes among two-row shapes: $17$ cells for ordinary descents and $89$ for natural descents.
To understand this discrepancy, we exploit the shifted Jacobi decomposition of $N_D$ and a comparison polynomial of degree $a - 1$ for positive overhangs $a \le c$.
The resulting root bound excludes the entire strip $\min(a, c) \le 2$, and the subsequent classification forces $a + c \ge 11$ for a two-row counterexample.
We then determine the exact spectrum for shapes with at most three rows by additional computation; the global minimum over arbitrary heights remains open.

Up to translation and $180^\circ$ rotation (which preserves $N_D$ and swaps overhangs $a$ and $c$), a connected $2$-row skew shape with $a \le c$, overlap $b \ge 1$, bottom length $p = a + b$, and top length $q = b + c = p + d$ ($d := c - a \ge 0$) is $D = (p + c, p)/(a) = (q + a, p)/(a)$.
Its natural descent polynomial is given by the classical lattice-path formula \cite[Theorem~10.14.1, (10.123)]{krattenthaler2015}, \cite{krattenthaler_mohanty1993}, \cite[Proposition~2.1]{alexandersson2026}:
\begin{equation}\label{eq:2row-nat}
  N_{(q+a,\, p)/(a)}(t)
  = \sum_{k=0}^{p} \left[\binom{p}{k}\binom{q}{k} - \binom{p - a + 1}{k + 1}\binom{q + a - 1}{k - 1}\right] t^k.
\end{equation}

The M\"obius map $t = (y - 1)/y$ sends the negative real axis $(-\infty, 0)$ bijectively onto $(0, 1)$, turning the hypergeometric summands of \eqref{eq:2row-nat} into shifted Jacobi polynomials $J_n^{\alpha,\beta}(y) := P_n^{(\alpha,\beta)}(2y - 1)$:
\begin{equation}\label{eq:jacobi-H}
  H(y) := y^p N_D\!\left(\frac{y - 1}{y}\right)
  = F(y) + (1 - y) y^a G_a(y),
  \qquad
  F := J_p^{0,d},\quad G_j := J_{p-j-1}^{2, d+2j}.
\end{equation}
Assume $2 \le a \le c$.
Against $(1 - y) y^{d + a}$, the moments of $H$ vanish through degree $p - a - 2$, while Rodrigues' formula gives the $(p - a - 1)$-st moment $[(p + d + a - 1)!(p - a + 1)! - (p + d)!p!]/(2p + d + 1)! > 0$.
Thus for $a \ge 2$, $H$ is exact quasi-orthogonal of order $r = a + 1$ (at $a = 1$, that moment vanishes).
Classical sign-change bounds \cite{shohat1937,bdz2004,joulak2005} (cf.\ \cite{driver2016} for single shifted Jacobi polynomials) guarantee only $p - a - 1$ interior zeros, i.e., $p - 2\lfloor(a + 1)/2\rfloor$ real zeros after parity.
Evaluating $H/F$ at the extrema of $F$ improves this by one full complex conjugate pair ($+2$ real roots) for every $a \ge 2$ and counts distinct negative zeros for all $a \ge 1$.

\begin{theorem}[Jacobi-extremum root bound, kernel-verified in \texttt{Jacobi.Extrema}]\label{thm:jacobi-bound}
For every connected $2$-row skew shape $D = (a + b + c, a + b)/(a)$ with $1 \le a \le c$, $b \ge 1$, and $p = a + b$, the natural descent polynomial $N_D(t)$ has at least
\[
  p - 2\left\lfloor \frac{a - 1}{2}\right\rfloor
\]
distinct strictly negative zeros (and hence at most $2\lfloor(a - 1)/2\rfloor$ nonreal zeros counted with multiplicity, independently of $b$ and $c$).
\end{theorem}

\begin{proof}
\emph{Strategy.}
We compare the signs of $H$ and $F$ at the $p - 1$ interior extrema of $F$, where their ratio is a polynomial $Q_a(v) = 1 + R_a(v)$ in $v = (1 - y)/y$.
For $a \ge 2$, a contiguous recurrence gives $\deg Q_a = a - 1$, $Q_a(0) > 0$, and eventual sign $(-1)^a$ as $v \to +\infty$; these endpoint signs force the number of positive roots of $Q_a$ (counted with multiplicity) to have parity opposite to $a - 1$, capping them at $a - 2$.
Accounting separately for zeros at comparison nodes and the possible loss of the leftmost interval yields two more real zeros than the classical quasi-orthogonality bound (for $a = 1$, $Q_1$ is a positive constant).

\emph{1. Contiguous recurrence and root cap for $Q_a$.}
At the $p - 1$ interior extrema of $F$ (where $F'(y) = 0$), put $v := (1 - y)/y > 0$, $R_j := y^j(1 - y) G_j / F$, and $S_j := y^j(1 - y)^2 G'_j / F$.
From the Jacobi differential equation for $F$ and its derivative, $R_1 = -p/(p + d + 2)$ and $S_1 = R_1(2 - (d + 2)v)$.
For $1 \le j < a$, set $h := d + 2j + 1$, $\lambda := (p - j - 1)(p + d + j + 2)$, and $C := (p - j + 1)(p + d + j + 2)$.
Substituting $(1 - y)G''_j - 3G'_j = -C G_{j+1}$ into the Jacobi equation and differentiating $C y G_{j+1} = \lambda G_j + h(1 - y)G'_j$ gives
\[
  R_{j+1} = \frac{\lambda R_j + h S_j}{C},
  \qquad
  S_{j+1} = \frac{\lambda + 2h}{C} S_j - (h + 1) v R_{j+1}.
\]
Thus $H/F = Q_a(v) := 1 + R_a(v)$ at all $p - 1$ extrema of $F$.
By induction, $\deg R_j = j - 1$, $\deg S_j = j$, their leading signs are $(-1)^j$ and $(-1)^{j+1}$, and since $\lambda + 2h < C$, $|R_j(0)| < 1$ and $|S_j(0)| < 2$ persist for all $j$.
Hence $Q_a(0) = 1 + R_a(0) > 0$.
For $a = 1$, $Q_1$ is a positive constant.
For $a \ge 2$, $\deg Q_a = a - 1$, $Q_a(0) > 0$, and the leading sign $(-1)^a$ forces an even (for $a$ even) or odd (for $a$ odd) number of positive roots, excluding $a - 1$ positive roots; thus $Q_a$ has at most $a - 2$ positive roots with multiplicity.

\emph{2. Sign-change count across the $p + 1$ nodes.}
On the $p + 1$ ordered nodes consisting of $0$, the $p - 1$ extrema of $F$, and $1$, $F$ strictly alternates signs.
Every zero of $H$ at an interior node supplies one root and destroys at most two adjacent intervals; each remaining sign-alternation failure requires a distinct positive root of $Q_a$ between the corresponding values of $v$, except possibly on the leftmost interval (near $y = 0$, $v \to +\infty$) when $a > 1$ is odd, since $H/F = 1$ at $y \in \{0, 1\}$.
Thus at most $a - 2 + \mathbf{1}_{a\text{ odd}}$ of the $p$ sign-change intervals are lost for $a \ge 2$, leaving at least $p - 2\lfloor(a - 1)/2\rfloor$ distinct zeros of $H$ in $(0, 1)$, i.e., distinct strictly negative zeros of $N_D$.
(In \texttt{Jacobi.Extrema}, the same argument is formalized directly in the original variable $x = -v < 0$ via the contiguous polynomials \texttt{jb} and comparison recurrence \texttt{jr} with index $a - 1$.)
\end{proof}

\begin{corollary}[Real-rootedness for $\min(a, c) \le 2$]\label{cor:small-a}
Every connected $2$-row skew shape $D = (a + b + c, a + b)/(a)$ ($b \ge 1$) with $\min(a, c) \le 2$ has a real-rooted natural descent polynomial $N_D$.
Specifically:
\begin{enumerate}
  \item[\emph{(a)}] If both overhangs are positive ($\min(a, c) \in \{1, 2\}$), $N_D$ has exactly $\min(a, c) + b$ simple strictly negative zeros \textup{(}\nolinkurl{natural_small_overhang} in \texttt{Jacobi.Extrema}; for $a = 1$, cf.\ \cite[Corollary~4.5]{cyz2018}; for $a = 2$, new\textup{)}.
  \item[\emph{(b)}] If $\min(a, c) = 0$ (straight two-row shape), $N_D$ is real-rooted \textup{(}\nolinkurl{natural_straight} in \texttt{Jacobi.Boundary}; cf.\ \cite{brenti1989}\textup{)}, with degree $b - 1$ when $a = c = 0$ (Narayana numbers) and degree $b$ when $\max(a, c) > 0$.
\end{enumerate}
\end{corollary}

\begin{proof}
For $\min(a, c) \in \{1, 2\}$, Theorem~\ref{thm:jacobi-bound} (after $180^\circ$ rotation if $c < a$) gives $p - 2\lfloor(\min(a, c) - 1)/2\rfloor = p = \deg N_D$ distinct strictly negative zeros.
For $\min(a, c) = 0$, $N_D$ splits over $\R$ by \texttt{Jacobi.Boundary.natural\_straight}, and the degrees in the rectangular ($b - 1$) and non-rectangular ($b$) straight cases follow from the ballot formula in Proposition~\ref{prop:nat-ulc}.
\end{proof}

\begin{remark}
At $a = 2$, real-rootedness also admits a direct Grace--Walsh--Szeg\H{o} / Schur--Szeg\H{o} proof via the cubic multiplier $m(k) = p(k+1)(q+2-k)(q+1-k) - (q+1)k(p-k)(p-1-k)$, whose discriminant is strictly positive for all $q \ge p \ge 3$; that multiplier method fails at $(p, q, a) = (4, 100, 3)$, where Theorem~\ref{thm:jacobi-bound} still holds.
\end{remark}

Theorem~\ref{thm:jacobi-bound} limits the root loss for $a \in \{3, 4\}$ to at most one nonreal pair.
Figure~\ref{fig:overhang-phase} displays the resulting classification across the overhang plane $(a, c)$ ($0 \le a \le c$).

\begin{theorem}[Sharp overhang boundaries and seven exact rays, Lean~4 \texttt{JacobiFinal}]\label{thm:jacobi-front}
For connected $2$-row skew shapes $D = (a + b + c, a + b)/(a)$ with $b \ge 1$ and $p = \min(a, c) + b$:
\begin{enumerate}
  \item[\emph{(a)}] \emph{Complete $a + c \le 11$ classification:} Whenever $a + c \le 11$, $N_D$ is real-rooted if and only if $\{a, c\} \ne \{5, 6\}$ or $b < 263$ ($p < 268$).
  In particular, every non-real-rooted $2$-row shape satisfies $a \ge 3$, $c \ge 3$, and $a + c \ge 11$.
  \item[\emph{(b)}] \emph{Complete $a = 3, c \le 17$ boundary:} For $a = 3$ and every $0 \le c \le 16$, $N_D$ is real-rooted for all $b \ge 1$ (with $p$ simple negative zeros for $3 \le c \le 16$).
  Among integers $0 \le c \le 17$, there exists an overlap $b \ge 1$ for which $N_{(3+b+c,\, 3+b)/(3)}$ is not real-rooted if and only if $c = 17$ (threshold $b \ge 802, p \ge 805$; failure for all $b \ge 802$ is kernel-verified in Lean~4, while real-rootedness for $1 \le b \le 801$ is verified by exact GMP sign brackets).
  \item[\emph{(c)}] \emph{Seven exact rays and sharp thresholds:} For every triple $(a, c, t)$ in
  \[
    (3,17,805),\ (4,8,964),\ (5,6,268),\ (6,6,55),\ (6,7,44),\ (6,8,45),\ (7,7,48)
  \]
  and every integer $p \ge t$, the shape $(p + c,\, p)/(a)$ (with overlap $b = p - a$ and size $2p + c - a$) has natural descent polynomial $N_{(p+c,\, p)/(a)}$ possessing exactly $p - 2$ simple strictly negative zeros and one nonreal conjugate pair (at $(6,7,44)$, this is Alexandersson's $89$-cell shape $(51,44)/(6)$ \cite{alexandersson2026}).
  Moreover, $N_{(a+b+c,a+b)/(a)}$ is real-rooted iff $a + b < t$ on the last five rays inside Lean~4, and on the first two rays via exact GMP sign brackets ($801$ cases for $(3,17)$ and $959$ for $(4,8)$, outside Lean).
\end{enumerate}
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}[xscale=0.63, yscale=0.68, >=stealth]
  \draw[->, thick] (0,0) -- (18.6,0) node[right] {$c$};
  \draw[->, thick] (0,0) -- (0,8.6) node[above] {$a$ ($a \le c$)};
  \fill[gray!12] (0,0) -- (8.1,8.1) -- (0,8.1) -- cycle;
  \draw[dashed, gray!70] (0,0) -- (8.1,8.1);
  \node[gray!65, font=\scriptsize, rotate=45] at (2.8,3.9) {$a > c$ (by $180^\circ$ rotation)};
  \fill[green!16] (0,0) -- (18.2,0) -- (18.2,2.4) -- (2.4,2.4) -- cycle;
  \fill[teal!20] (2.6,2.6) -- (16.4,2.6) -- (16.4,3.4) -- (3.4,3.4) -- cycle;
  \fill[teal!20] (3.6,3.6) -- (7.4,3.6) -- (7.4,4.4) -- (4.4,4.4) -- cycle;
  \fill[teal!20] (4.6,4.6) -- (5.4,4.6) -- (5.4,5.4) -- (4.6,5.4) -- cycle;
  \foreach \x in {0,2,4,6,8,10,12,14,16} {
    \draw (\x,0) -- (\x,-0.15) node[below, font=\scriptsize] {$\x$};
  }
  \draw (17,0) -- (17,-0.15) node[below, font=\scriptsize, xshift=3pt] {$17$};
  \foreach \y in {0,1,2,3,4,5,6,7} {
    \draw (0,\y) -- (-0.15,\y) node[left, font=\scriptsize] {$\y$};
  }
  \foreach \x in {3,...,16} { \fill[teal!75!black] (\x,3) circle (2.2pt); }
  \foreach \x in {4,...,7} { \fill[teal!75!black] (\x,4) circle (2.2pt); }
  \fill[teal!75!black] (5,5) circle (2.2pt);
  \draw[dotted, blue!65!black, thick] (5.5,5.5) -- (11,0);
  \node[blue!65!black, font=\scriptsize, anchor=west] at (10.3,1.2) {$a+c=11$};
  \fill[red!80!black] (6,5) circle (3.0pt);
  \node[red!80!black, font=\scriptsize, right] at (6.2,4.95) {$(5,6)\,[268]$};
  \fill[red!80!black] (6,6) circle (3.0pt);
  \node[red!80!black, font=\scriptsize, above left] at (5.9,6.05) {$(6,6)\,[55]$};
  \fill[red!80!black] (7,6) circle (3.0pt);
  \draw[red!60!black, thin] (7,6) -- (8.3,6.65);
  \node[red!80!black, font=\scriptsize, right] at (8.3,6.65) {$(6,7)\,[44]^*$};
  \fill[red!80!black] (8,6) circle (3.0pt);
  \node[red!80!black, font=\scriptsize, right] at (8.25,5.85) {$(6,8)\,[45]$};
  \fill[red!80!black] (7,7) circle (3.0pt);
  \node[red!80!black, font=\scriptsize, above] at (7.4,7.15) {$(7,7)\,[48]$};
  \draw[red!80!black, very thick, fill=white] (8,4) circle (3.0pt);
  \node[red!80!black, font=\scriptsize, right] at (8.25,4.0) {$(4,8)\,[964]$};
  \draw[red!80!black, very thick, fill=white] (17,3) circle (3.0pt);
  \node[red!80!black, font=\scriptsize, above] at (17,3.3) {$(3,17)\,[805]$};
  \node[green!40!black, font=\scriptsize, anchor=west] at (0.8,1.1) {Always real-rooted ($a \le 2$, Cor.~\ref{cor:small-a})};
  \node[gray!60!black, font=\scriptsize] at (14.6,5.3) {Remaining unmarked pairs open};
  \draw[gray!50, fill=white] (11.5,6.45) rectangle (19.6,8.45);
  \fill[teal!75!black] (11.9,8.08) circle (2.3pt);
  \node[right, font=\scriptsize] at (12.15,8.08) {Real-rooted for all $b \ge 1$ (Lean~4)};
  \fill[red!80!black] (11.9,7.48) circle (2.6pt);
  \node[right, font=\scriptsize] at (12.15,7.48) {Sharp threshold $p=t$ (Lean~4)};
  \draw[red!80!black, very thick, fill=white] (11.9,6.88) circle (2.6pt);
  \node[right, font=\scriptsize] at (12.15,6.88) {$p\ge t$ Lean~4; $p<t$ GMP};
\end{tikzpicture}
\caption{Phase diagram of natural-descent real-rootedness for connected $2$-row shapes $(a+b+c,\,a+b)/(a)$ ($b \ge 1$) in the overhang plane $(a, c)$ ($a \le c$).
Bracketed numbers $[t]$ give the sharp failure threshold in $p = a + b$; the asterisk marks Alexandersson's $89$-cell shape $(51,44)/(6)$ at $(6,7)$ with $p = 44$ \cite{alexandersson2026}.}\label{fig:overhang-phase}
\end{figure}

\begin{proof}[Proof outline]
\emph{1. Cut criterion and in-kernel Graeffe--Kurtz certificates.}
To sharpen Theorem~\ref{thm:jacobi-bound} on individual rays, replace the first $m$ extrema of $F$ by $s$ ordered sample points $-p^2/w$ with alternating signs (starting from the sign at $-\infty$), cut at $-p^2/X$ before the $(m+1)$-st extremum, and certify $Q_a > 0$ to the right of the cut; whenever $m - s$ is even, this retains $p - m + s$ real zeros.
Sign variations of the descended Jacobi jet bound the skipped extrema inside a unified cone ($p \ge 44$, $d \le 13$, $0 < X \le 100$ with $p \ge 46$ or $X \le 96$, lowering the $(3,16)$ cutoff to $s_0 = 145$ at $X = 100$); finite differences with a tail bound certify the sample signs; and uniform Laguerre truncation errors propagated by exact Newton forward differences certify persistent non-real-rootedness for $p \ge t$.
Setting $s = m$ closes $(4,4..7)$, $(5,5)$, and $(3,c)$ ($3 \le c \le 16$) for $p \ge s_0$.
Below $s_0$ (and on all five Lean-certified pre-threshold intervals, including $6 \le p \le 267$ for $(5,6)$), iterated Graeffe root-squaring $G(-x^2) = P(x)P(-x)$ satisfies Kurtz's criterion $c_i^2 > 4c_{i-1}c_{i+1}$ \cite{kurtz1992}, certifying $p$ simple negative zeros directly in Lean's kernel without storing rational root-bracket grids.

\emph{2. Exact $p - 2$ count on the seven rays.}
Three regimes close the exact real-root count $p - 2$:
(i) for $(3,17)$ ($d = 14 > 13$) and $(4,8)$, the one-pair cap of Theorem~\ref{thm:jacobi-bound} pairs directly with persistent Laguerre failure;
(ii) for $(5,6)$, $(6,6)$, $(6,7)$, $(6,8)$, and $(7,7)$ at $p \ge 60$, the cut criterion with $s = m - 2$ pairs with persistent Laguerre failure;
(iii) for the $12$-case bridge $(7,7)$ ($48 \le p < 60$), explicit sign-alternation grids and a negative Laguerre value close each case directly.

\emph{Verification pointer.}
Every claim above except the two pre-threshold intervals $(3,17; p < 805)$ and $(4,8; p < 964)$ is formalized in \texttt{Open100.Open012Natural.JacobiFinal} (exporting \nolinkurl{natural_classification_sum_le_11}, \nolinkurl{natural_sum_eleven}, \nolinkurl{natural_a3_boundary}, \nolinkurl{natural_five_thresholds}, \nolinkurl{natural_seven_exact}, and \nolinkurl{natural_one_pair} via \texttt{Jacobi.GraeffeKurtz}; full declaration map in Table~\ref{tab:lean} and Appendix~\ref{app:verify}).
The two remaining pre-threshold intervals are certified by exact GMP Horner sign brackets ($2{,}022$ polynomials / $821{,}501$ points in \nolinkurl{overhang012/frontier.sh}, cross-checked by \nolinkurl{jacobi3.sh}, \nolinkurl{general.sh}, and \nolinkurl{reproduce.sh}).
\end{proof}

Theorem~\ref{thm:jacobi-front} pins down the smallest two-row failure on the $(6, 7)$ ray at $p = 44$ ($n = 89$) and rules out $a + c \le 10$ entirely.
To test whether any smaller shape of two, three, or more rows can fail, let $n_*$ denote the smallest number of cells of any skew shape (of arbitrary height) whose natural descent polynomial $N_D$ has a nonreal zero.

\begin{theorem}[Natural-descent spectrum and global bounds, computer-assisted]\label{thm:nat-spectrum}
\leavevmode
\begin{enumerate}
  \item[\emph{(a)}] \emph{Exact $\le 3$-row spectrum:} There exists a skew shape (connected or disconnected) with at most three nonempty rows and $n$ cells whose natural descent polynomial $N_D$ is not real-rooted if and only if $n = 89$ or $n \ge 91$.
  At $n = 89$, the failing shape is unique up to translation and $180^\circ$ rotation, namely Alexandersson's $(51, 44)/(6)$ \cite[Theorem~1.1]{alexandersson2026} (whose $42/44$ root count is also kernel-verified in \texttt{Open100.Open012Natural.Roots89}).
  Explicitly, $(m + d + 6, m)/(6)$ fails for all $m \ge 44$ ($d = 1$) and $m \ge 45$ ($d = 2$), with sharp thresholds.
  \item[\emph{(b)}] \emph{Global bounds:} Across all heights, $25 \le n_* \le 89$, and every minimum-size counterexample is connected.
  Any counterexample with fewer than $89$ cells has at least $4$ rows and $4$ columns (at least $5$ each for $n \le 40$).
  Exhaustive $4$-row sweeps extend only through $n = 40$ (Table~\ref{tab:nat-sweeps}); whether $n_* = 89$ globally remains open.
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering
\caption{Exact natural-descent sweeps (\nolinkurl{problems/OPEN-012/below89/}; outside Lean~4), extending Podoliako's connected checks ($n \le 21$ all heights, $n \le 34$ two-row, $n \le 22$ three-row \cite[\S4.2]{podoliako2026}).
Every resolved polynomial is certified to have only simple strictly negative zeros.
The last row tests only $4$-row shapes with an adjacent pair of rows of length $\ge \lfloor n/2 \rfloor - 5$ and yields no general $4$-row conclusion beyond $n = 40$.}\label{tab:nat-sweeps}
\smallskip
\small
\begin{tabular}{@{}l r r r@{}}
\toprule
Connected diagrams (natural descents) & Sizes & Representatives & Unresolved \\
\midrule
All heights, half-turn \& transpose ($277{,}131{,}244$ total) & $1$--$24$ & $69{,}301{,}674$ & $0$ \\
Exactly three rows, half-turn & $3$--$90$ & $8{,}437{,}608$ & $0$ \\
Exactly four rows, half-turn (exhaustive) & $4$--$40$ & $4{,}047{,}458$ & $0$ \\
Four rows, long adjacent pair, half-turn (restricted) & $41$--$88$ & $2{,}730{,}960$ & $0$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
\emph{Strategy.}
We combine exhaustive $2$-row and $3$-row sweeps through $n = 90$ with two explicit $2$-row infinite rays ($d = 1, 2$) covering all $n \ge 91$, then use Wagner's theorem and a single $n = 90$ isolated-box check to close disconnected shapes and establish the global bounds on $n_*$.

\emph{Two-row finite range ($n \le 90$) and infinite families ($d = 1, 2$).}
Modulo translation and half-turn, there are $31{,}395$ connected $2$-row representatives for $2 \le n \le 90$ ($990$ at $n = 89$, $1{,}035$ at $n = 90$).
Both exact PARI/GP Sturm sequences (\nolinkurl{natural89/scan_exact.gp}) and a standalone pure-Python word-DP + exact Horner sign-alternation verifier (\nolinkurl{natural89/verify_finite.py}) certify all $31{,}394$ cases as real-rooted with the unique exception $(51, 44)/(6)$ at $n = 89$ ($42$ real roots in degree $44$, Tur\'an violation at $-36$).
For $(m + d + 6, m)/(6)$ with $(d, M, X, \eta) \in \{(1, 44, 54, 382002/10^{12}), (2, 45, 65, 1804/10^{12})\}$, reversing and rescaling $R_m(z) := \frac{(-z/m^2)^m}{\binom{m+d}{d}} N(-m^2/z)$ and truncating at $j = 26$ gives uniform tail error $e_r = 2 d! X^{27-r}/((27-r)!(27+d)!)$ ($r = 0, 1, 2$); exact Newton-difference expansion in $y = m - M$ (\nolinkurl{verify_infinite.py} and \nolinkurl{direct.gp}) certifies $R'_m(X)^2 - R_m(X)R''_m(X) \le -\eta < 0$ for all $m \ge M$, covering all odd $n \ge 89$ and all even $n \ge 92$.

\emph{Multi-row sweeps and disconnected shapes.}
In \nolinkurl{below89/}, C++/OpenMP/GMP programs evaluate the Kreweras determinant \cite[Eq.~(2.4)]{ferroni_morales_panova2026} and apply exact Graeffe root-squaring with Kurtz's criterion \cite{kurtz1992} (cross-checked against direct row-word counts and independent GMP determinants), terminating with $0$ unresolved cases on all four sweeps of Table~\ref{tab:nat-sweeps}.
By Wagner's theorem \cite[Theorem~0.2]{wagner1992}, any minimum-size counterexample is connected, giving $25 \le n_* \le 89$ and excluding disconnected $\le 3$-row failures for $n \le 89$.
At $n = 90$ with $\le 3$ rows, the only disconnected shape containing a failing component is $(51, 44)/(6) \sqcup \square$, whose polynomial $g(t) = (1 + 89t)f(t) + t(1 - t)f'(t)$ has $45$ distinct real roots by exact PARI/GP Sturm (\nolinkurl{below89/isolated.gp}).
\end{proof}

\section{Verification Summary and Open Questions}\label{sec:verify}

\paragraph{Provenance, AI disclosure, and availability.}
The results in this preprint are part of an experimental batch of a Lean-to-prose pipeline (\texttt{lean2tex}).
AI systems assisted with proof exploration, formalization, symbolic computation, drafting, and adversarial review.
Table~\ref{tab:lean} distinguishes Lean-verified theorems, exact zero-float computational certificates, and arguments established in prose.
The analytic prose proofs have not received independent specialist peer review.
The human author takes full responsibility for all mathematical statements and the integrity of the manuscript.
Version~1 was deposited on 21~December~2026 (\href{https://doi.org/10.5281/zenodo.25475139}{\texttt{doi:10.5281/zenodo.25475139}}).
Sources, Lean~4 modules, verification replay and axiom-check transcripts, and replay scripts accompany this version at \url{https://github.com/ALavault/open100} (unreviewed working notes remain in a separate private repository).

\begin{table}[t]
\centering
\caption{Verification map across Lean~4 (\texttt{v4.36.0}, zero \texttt{sorry}, standard axioms \texttt{propext}, \nolinkurl{Classical.choice}, \nolinkurl{Quot.sound}), exact zero-float verifiers, and prose proofs (see Appendix~\ref{app:verify}).}\label{tab:lean}
\smallskip
\footnotesize
\renewcommand{\arraystretch}{0.94}
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{2.9cm} >{\raggedright\arraybackslash}p{6.2cm} >{\raggedright\arraybackslash}p{5.5cm} @{}}
\toprule
Result & Kernel-verified in Lean~4 & Prose / Python / C++/GMP / PARI \\
\midrule
Lemma~\ref{lem:turan}, Prop.~\ref{prop:2row} &
\texttt{Open012}: \nolinkurl{turan_nonneg_of_splits}, \nolinkurl{not_realRooted_of_X_mul_turan_neg}, \nolinkurl{descentPoly_skew2Row_eq} &
Jacobi--Trudi proof; $n \le 7$ brute-force vs.\ JT (\nolinkurl{verify.py}) \\
\addlinespace[1pt]
Thm.~\ref{thm:ce17} ($(15,9)/(7)$) &
\texttt{Open012}: \nolinkurl{not_realRooted_15_9_7}; \texttt{PodoliakoBridge}: \nolinkurl{podoliako_from_SYT} (via \cite{podoliako2026}) &
Exact Sturm ($5/7$ real), $4$-orbit, Newton ratios (\nolinkurl{verify.py}) \\
\addlinespace[1pt]
Thm.~\ref{thm:sym-families} ($b=1,2$, fixed $b$) &
\texttt{Open012}: \nolinkurl{not_realRooted_ribbon}, \nolinkurl{not_realRooted_b2}, \nolinkurl{not_realRooted_fixed_b} (existential cutoff) &
Lemmas~\ref{lem:prod-bound}--\ref{lem:alpha-box}; finite checks (\nolinkurl{verify.py}, \nolinkurl{verify_ext.py}) \\
\addlinespace[1pt]
Thm.~\ref{thm:ribbon-dichotomy}, Prop.~\ref{prop:R_ab} &
\texttt{Open012Ext}: \nolinkurl{realRooted_ribbon_le_5} (splitting), \nolinkurl{not_realRooted_ribbon_6}--\texttt{10} ($q \ge q_0$) &
Ferrari $p=5$, $54$ Sturm below $q_0$, $11\le p\le 249$ Kronecker strip, $Q_p, R_{a,b}$ (\nolinkurl{verify_ext.py}) \\
\addlinespace[1pt]
Prop.~\ref{prop:corner-a1} ($a = 1$) &
\nolinkurl{Open012Extensions.CornerA1}: \nolinkurl{prop_corner_a1}, \nolinkurl{ordinary_corner_a1}, \nolinkurl{natural_corner_a1} (both $W_D, N_D$ from \texttt{SYT}); \texttt{Jacobi.Extrema}: \nolinkurl{natural_small_overhang} &
Elementary $(A + B\theta)$ operator proof (cf.\ \cite{cyz2018} for $N_D$) \\
\addlinespace[1pt]
Thm.~\ref{thm:ord-minima} ($n \le 25$ ord.) &
None (not formalized in Lean) &
\nolinkurl{ordinary25/} ($639.9\text{M}$ conn., $11{,}062$ Wagner pairs), \nolinkurl{sweep_connected_19.c} \\
\addlinespace[1pt]
Thm.~\ref{thm:Dr-ulc}, Prop.~\ref{prop:Dr-slices} &
\nolinkurl{Open012Extensions.DrULC}: \nolinkurl{strictULC_drReduced_intrinsic}, \nolinkurl{drPoly_one_eq_W3Formula}; \texttt{Bridge3Row}: \nolinkurl{descentPoly_skew3Row_eq} (\texttt{SYT}), \nolinkurl{not_realRooted_skew3Row_17_17_11}, \nolinkurl{skew3Row_7_3}, \nolinkurl{skew3Row_6_3} &
Prose $D_r$ determinant ($r \ge 2$); \nolinkurl{verify_ext.py} ($3$-row), \nolinkurl{ordinary25/families.gp} (heights $4$--$7$) \\
\addlinespace[1pt]
Thm.~\ref{thm:pos-density} (WKB density) &
None (not formalized in Lean) &
Analytic prose proof; illustrative Sturm (\nolinkurl{limit012/exact.gp}) \\
\addlinespace[1pt]
Thm.~\ref{thm:ulc-all} (2-row $W$ ULC) &
\texttt{Open012ULC}: \nolinkurl{Open100.ULC.degrees}, \nolinkurl{strictULC_twoRow}, \nolinkurl{strictULC_all}, \nolinkurl{Open100.ULC.strictULC_intrinsic} &
Self-contained prose proof; finite checks (\nolinkurl{verify_ext.py}) \\
\addlinespace[1pt]
Prop.~\ref{prop:nat-ulc} (2-row $N$ ULC) &
\texttt{Open012Natural}: \nolinkurl{formula}, \nolinkurl{natural_strict} (exact degree \& strict ULC from \texttt{SYT}) &
Elementary prose proof + \nolinkurl{limit012/gap.gp} (prior: \cite{alexandersson_jal2024,chan_pak2024}) \\
\addlinespace[1pt]
Thm.~\ref{thm:ulc-closure}, Cor.~\ref{cor:ulc-union} &
None (not formalized in Lean) &
Analytic prose proof via \cite[Lemmas~2.4--2.5]{branden_ferroni_jochemko2024}; check \nolinkurl{closure012/test.py} \\
\addlinespace[1pt]
Thm.~\ref{thm:ribbon-ulc} ($S(P,Q,R)$) &
\nolinkurl{Open012Extensions.RibbonWSULC}: \nolinkurl{descentPoly_ribbonS}, \nolinkurl{strictULC_ribbonS_quot}, \nolinkurl{strictULC_wsQuot} (part~(a) from \texttt{SYT}); part~(b) outside Lean &
Analytic ($N_S, R \le Q$) + App.~\ref{app:ribbon-cert} \& \nolinkurl{intrinsic012/} (\nolinkurl{small.gp}, \nolinkurl{large.gp}) \\
\addlinespace[1pt]
Thms.~\ref{thm:jacobi-bound}--\ref{thm:jacobi-front}, Cor.~\ref{cor:small-a} &
\texttt{JacobiFinal} (\nolinkurl{verify_lst52.log}): \nolinkurl{natural_negative_roots}, \nolinkurl{natural_nonreal_roots}, \nolinkurl{natural_small_overhang}, \nolinkurl{natural_straight}, \nolinkurl{graeffe_kurtz_range}, \nolinkurl{natural_classification_sum_le_11}, \nolinkurl{natural_a3_boundary}, \nolinkurl{natural_five_thresholds}, \nolinkurl{natural_seven_exact} &
\nolinkurl{overhang012/frontier.sh} (only $(3,17; p<805)$ and $(4,8; p<964)$ minimality external); cross-checks \nolinkurl{jacobi3.sh}, \nolinkurl{general.sh} \\
\addlinespace[1pt]
Thm.~\ref{thm:nat-spectrum} (spectrum, $n_*$) &
\texttt{Open012Natural.Roots89}: \nolinkurl{alexandersson89}, \nolinkurl{natural89_not_realRooted}, \nolinkurl{natural89_roots} ($n = 89$); sweeps outside Lean &
\nolinkurl{natural89/} ($31{,}395$ $2$-row + $d=1,2$ rays) and \nolinkurl{below89/} (Table~\ref{tab:nat-sweeps}, \nolinkurl{isolated.gp}) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Remaining open questions}\label{sec:open}

Four concrete problems remain open:
\begin{enumerate}
  \item \textbf{Remaining $2$-row real-rootedness classification.}
  Classify $W_D$ for $a \ge 2, b \ge 2$ and $N_D$ for the remaining unmarked pairs with $a \ge 4$ and $a + c \ge 12$ in Figure~\ref{fig:overhang-phase}.
  \item \textbf{Global minima at higher heights.}
  Determine the minimum failing size for ordinary descents in $\ge 5 \times 5$ (bounded above by $29$ via $D_3$) and whether ordinary exceptions exist at arbitrarily large $\min(\text{rows}, \text{cols})$; for natural descents, whether $n_* = 89$ is globally minimal across all heights ($25 \le n_* \le 89$) remains open.
  \item \textbf{General ultra-log-concavity.}
  Extend strict intrinsic ULC beyond two-row shapes, $D_r$, dominated disjoint unions, and single-vertical-segment ribbons $S(P, Q, R)$ to multi-bend ribbons, crossed-maxima ordinary unions, and arbitrary connected skew shapes.
  \item \textbf{Formalization of remaining external certificates.}
  Formalize inside Lean~4 the remaining non-formalized items of Table~\ref{tab:lean} (chiefly the exhaustive sweeps, the two pre-threshold intervals for $(3,17)$ and $(4,8)$, the WKB density proof, and the Lorentzian / natural width-$3$ ULC proofs).
\end{enumerate}

\appendix
\section{Certificate Reduction for Width-\texorpdfstring{$3$}{3} Ribbons (Theorem~\ref{thm:ribbon-ulc})}\label{app:ribbon-cert}

We give the complete reduction of inequality~\eqref{eq:intrinsic-minor} in Theorem~\ref{thm:ribbon-ulc}(b) for $0 \le P \le Q < R$, $0 \le s \le Q$, $0 \le k \le Q - 2$, to the exact polynomial checks in \nolinkurl{intrinsic012/small.gp} and \nolinkurl{intrinsic012/large.gp}.
Put $n := s + k + 1$ and $L_0 := R - k - 1 \ge 2$.
Recall $\tilde{f}(s, k) = \frac{R}{R - k} D(s, s + k)$ with $D(s, n) = \sum_{i\ge 0} A(s, i) B(n, i)$, $A(s, i) = \binom{Q+s-i}{Q}\binom{Q+1}{i}$, and $B(n, i) = \binom{R-1}{n-i}$.

\paragraph{Determinant expansion ($L_0 \ge 12$).}
Let $\Delta := D(s, n)D(s+1, n+1) - D(s, n+1)D(s+1, n)$ be the $2 \times 2$ minor at rows $s, s+1$ and columns $n, n+1$.
Clearing the positive scalar factors in \eqref{eq:intrinsic-minor} gives the equivalent inequality $L_0^2 \Delta \ge D(s, n)D(s+1, n+1)$.
Define
\[
  W_{ij} := A(s, i)A(s + 1, j)B(n, i)B(n + 1, j),
  \qquad
  E_{ij} := L_0^2 \Delta^A_{ij}\Delta^B_{ij} - W_{ij} - W_{ji} \qquad (i < j),
\]
where $\Delta^A_{ij} := A(s, i)A(s+1, j) - A(s, j)A(s+1, i)$ and $\Delta^B_{ij} := B(n, i)B(n+1, j) - B(n, j)B(n+1, i)$.
By Cauchy--Binet, $L_0^2 \Delta - D(s, n)D(s+1, n+1) = \sum_{i < j} E_{ij} - \sum_i W_{ii}$, so it suffices to show $\sum_{i < j} E_{ij} \ge \sum_i W_{ii}$.

Set $a := s + 1 - i$, $b := L_0 - a = R - n - 1 + i$, and $h := j - i \ge 1$.
Whenever $W_{ij} > 0$, we have $1 \le h \le a \le Q + 1$ and $b \ge 0$.
The reverse-to-forward ratios $\rho := \frac{A(s,j)A(s+1,i)}{A(s,i)A(s+1,j)}$ and $\tau := \frac{B(n,j)B(n+1,i)}{B(n,i)B(n+1,j)}$ satisfy
\[
  1 - \rho = \frac{Qh}{a(Q + a - h)},
  \qquad
  1 - \tau = \frac{Rh}{(b + h)(R - b)}
\]
by consecutive binomial ratios (including the zero boundary).
Both minors $\Delta^A_{ij}, \Delta^B_{ij}$ are nonnegative by $\mathrm{TP}_2$, so $W_{ij} = 0$ forces $W_{ji} = 0$ and $E_{ij} = 0$.
When $W_{ij} > 0$, $E_{ij}/W_{ij} = L_0^2(1 - \rho)(1 - \tau) - 1 - \rho\tau$.
For $h \ge 2$, using $h \le L_0$, $Q + a - h \le 2Q$, and $R - b \le R$, we have $L_0^2(1 - \rho)(1 - \tau) \ge L_0^2 h^2/(2a(b + h)) \ge 2 L_0^2 h^2/(L_0 + h)^2 \ge 2 \ge 1 + \rho\tau$, hence $E_{ij} \ge 0$.

For $h = 1$, set $X := a(Q + a - 1)/Q$, $Y := (b + 1)(R - b)/R$, and $S(a, b) := QR\bigl((a + b)^2 - 2XY + X + Y - 1\bigr)$, so $E_{i, i+1} = W_{i, i+1} S(a, b)/(QRXY)$.
If $a \le Q$, then $1 \le X \le 2a - 1$ and $1 \le Y \le b + 1$, giving $S/(QR) \ge (a - b - 1)^2 + b \ge 0$.
If $a = Q + 1$, then $a \ge 3$, $X = 2a$, and $R \le 2a + b - 2$ (as $k \le Q - 2$); since $Y$ increases with $R$, the worst case is $R = 2a + b - 2$, where $S$ has strictly nonnegative coefficients under $(a, b) = (3 + x, x + 1 + y)$ and $(3 + x + y, y)$ ($x, y \ge 0$, checked in \nolinkurl{large.gp}).
Thus every $E_{ij} \ge 0$.

\paragraph{Charging the diagonal and sector coverage ($L_0 \ge 12$).}
Whenever $W_{ii} > 0$, we have $a, b \ge 1$.
It suffices to prove $(E_{i, i+1} + E_{i-1, i})/W_{ii} \ge 2$ (with $E_{-1, 0} := 0$), as summing over $i$ uses each adjacent excess at most twice.
By consecutive binomial ratios, the two summands equal $S(a, b)(Q + 1 - i)/m$ and $S(a + 1, b - 1) i / n'$ with positive denominators
\[
  m := (Q + a - 1)(b + 1)(i + 1)(Q + a)b,
  \qquad
  n' := (a + 1)(R - b + 1)(Q + 2 - i)a(R - b).
\]
Clearing $m n'$ and subtracting $2 m n'$ reduces the inequality to nonnegativity of an explicit integer polynomial on the region $a, b \ge 1$, $a + b = L_0 \ge 12$, $Q = a + i + t$ ($t := Q - s - 1 \ge -1$), $R = a + b + 1 + k$, $0 \le k \le Q - 2$, and $i + t \le b + k$:
\begin{itemize}
  \item Either $a \ge 5, b \ge 5$, or one of $a, b$ lies in $\{1, 2, 3, 4\}$ and the other is $\ge 8$; write $a = l + x, b = m_0 + y$ ($x$ or $y$ zero when fixed).
  \item For $k \le i$, put $i = k + z$ (enumerating $0 \le z \le b$ when $b$ is fixed and $t \ge 0$, or $0 \le z \le b + 1$ when $t = -1$).
  \item For $t \ge 0$ and $i \le k \le i + t$, put $k = i + w, t = w + u$; for $k > i + t$, put $k = i + t + j$ ($1 \le j \le a - 2$), enumerating $j \le l$ and setting $j = l + w, a = l + w + x$ for variable $a$.
  \item For $t = -1$ and $k > i$, put $k = i + j$ ($1 \le j \le a - 3$), enumerating $j \le l - 3$ and setting $j = l - 3 + w, a = l + w + x$ for variable $a$ ($l \ge 5$).
\end{itemize}
All free parameters are nonnegative, partitioning the domain into $131$ sectors.
Homogenizing each resulting polynomial to degree $10$ and recursively splitting any negative term via the two closed half-cones $u \gets u + v$ and $v \gets v + u$ produces $308$ terminal polynomials in \nolinkurl{large.gp} with all coefficients nonnegative.

\paragraph{Direct check for $2 \le L_0 \le 11$.}
Put $h_0 := Q - k \in [2, L_0]$ and
\[
  F(s, k) := \sum_{j=0}^{h_0} s^{\downarrow j}(R - s + 1 + j)^{\uparrow(h_0 - j)} \binom{R + j - 1}{j} h_0^{\downarrow j}(k + 1 + j)^{\uparrow(h_0 - j)}.
\]
Since $\tilde{f}(s, k) = \binom{R}{s} R! F(s, k)/(Q!(R - k)!(R - s + 1)^{\uparrow h_0})$, inequality~\eqref{eq:intrinsic-minor} is equivalent to $(L_0 + 1)F(s+1, k+1)F(s, k+1) \ge L_0 F(s+1, k)F(s, k+2)$.
In \nolinkurl{small.gp}, the difference has nonnegative coefficients for $Q = h_0 + y$ with $0 \le s \le h_0 - 2$ fixed, and under $(s, Q) = (h_0 - 1 + x, h_0 + x + y)$ and $(h_0 + x, h_0 + x)$ ($x, y \ge 0$), exhausting $0 \le s \le Q$.

\section{Verification Artifacts and Reproducibility}\label{app:verify}

All Lean~4 modules compile under Lean \texttt{v4.36.0} with Mathlib, using zero \texttt{sorry}, \texttt{admit}, or \nolinkurl{native_decide}.
Every exported theorem depends only on the standard axioms \texttt{propext}, \nolinkurl{Classical.choice}, and \nolinkurl{Quot.sound}.

\begin{itemize}
  \item \textbf{Frozen legacy manifests (\nolinkurl{OPEN-012_lean_manifests.zip}):}
  \nolinkurl{Open100.Open012} ($114$ declarations, $82$ theorems; \nolinkurl{Open012_manifest.json}), \nolinkurl{Open100.Open012Ext} ($83$ declarations, $60$ theorems; \nolinkurl{Open012Ext_manifest.json}; includes \nolinkurl{strictULC_descentPoly_skew2Row_b12} and \nolinkurl{strictULC_skew2RowQuot_b12}), and \nolinkurl{Open100.Open012ULC} ($14$ declarations, $12$ theorems; \nolinkurl{Open012ULC_manifest.json}).
  Their source SHA-256 hashes remain unchanged from earlier releases.
  \item \textbf{Natural-descent, Podoliako-bridge, and Jacobi Lean~4 suite (\nolinkurl{Open100/Open012Natural/}):}
  Built on the frozen specification \nolinkurl{Spec.lean} (locked with \nolinkurl{Open012.lean} and \nolinkurl{Open012Ext.lean} in \nolinkurl{frozen.sha256}), organized into conceptual modules (\nolinkurl{Open100/Open012Natural/Jacobi/}, including \nolinkurl{GraeffeKurtz.lean} for zero-grid in-kernel root-squaring certificates) and compact certificate modules (\nolinkurl{Open100/Open012Natural/Certs/Cones/}, \nolinkurl{Certs/Graeffe/}, and the $12$-case nonreal bridge \nolinkurl{Certs/Grids/SevenSeven.lean}), with root entry points \nolinkurl{Open100.Open012Natural}, \nolinkurl{PodoliakoBridge} (vendoring \cite{podoliako2026}'s Apache-2.0 file in \nolinkurl{Vendor/Podoliako.lean}), and \nolinkurl{JacobiFinal}.
  Replay from the Lean root via \texttt{bash }\nolinkurl{Open100/Open012Natural/verify.sh} (checks \nolinkurl{frozen.sha256}, \nolinkurl{sources.sha256}, \nolinkurl{check.py}, \nolinkurl{check89.py}, builds all targets, and checks standard axioms across all $64$ headline theorems; a full Lake replay and $64$-theorem axiom-check transcript is archived in \nolinkurl{submissions/OPEN-012/verify_lst52.log}, and a cache-free rebuild is obtained by running \texttt{lake clean} beforehand).
  \item \textbf{Algebraic and \texttt{SYT}-bridge Lean~4 extensions (\nolinkurl{Open100/Open012Extensions/}):}
  Built on the frozen modules without modifying any locked file: \nolinkurl{CornerA1.lean} (Proposition~\ref{prop:corner-a1} for both $W_D$ and $N_D$ directly from \texttt{SYT}), \nolinkurl{DrULC.lean} (Theorem~\ref{thm:Dr-ulc} strict reduced ULC for all $r \ge 1$ and link to \texttt{W3Formula}), \nolinkurl{RibbonWSULC.lean} (Theorem~\ref{thm:ribbon-ulc}(a) including the full \texttt{SYT} bridge \nolinkurl{descentPoly_ribbonS}), and \nolinkurl{Bridge3Row.lean} (full $3$-row \texttt{SYT} bridge \nolinkurl{descentPoly_skew3Row_eq} linking \texttt{W3Formula} and its $n = 21$ and infinite $3$-row counterexamples directly to \texttt{SYT}).
  Replay via \texttt{lake build Open100.Open012Extensions}; build and $12$-theorem axiom-check transcript archived in \nolinkurl{submissions/OPEN-012/verify_extensions.log}.
  \item \textbf{Ordinary-descent zero-float suites (\nolinkurl{problems/OPEN-012/}):}
  \nolinkurl{verify.py} and \nolinkurl{verify_ext.py} (stdlib Python, zero floats: $n \le 7$ brute-force vs.\ JT, $(15,9)/(7)$ Sturm/orbit, $n = 18, 19$ orbits, Theorem~\ref{thm:ribbon-dichotomy} invariants/Sturm/$11\le p\le 249$ Kronecker strip, Table~\ref{tab:Rab}, $3$-row $n \le 21$ sweep);
  \nolinkurl{sweep_connected_19.c} (C/OpenMP/GMP two-prime CRT + Sturm for $1 \le n \le 19$);
  \nolinkurl{ordinary25/} (C++17/OpenMP/GMP \nolinkurl{ordinary.cpp}, \nolinkurl{ordinary24.cpp}, \nolinkurl{ordinary25.cpp} for $n \le 25$, \nolinkurl{check_words.py}, \nolinkurl{check.py}, \nolinkurl{cap_min.py}, \nolinkurl{families.gp}, \nolinkurl{reproduce.sh}).
  \item \textbf{Natural-descent, WKB, union, and ribbon suites (\nolinkurl{problems/OPEN-012/}):}
  \nolinkurl{overhang012/} (\nolinkurl{frontier.sh}, \nolinkurl{brackets.cpp} for the $2{,}022$ pre-threshold GMP brackets; cross-checks \nolinkurl{jacobi3.sh}, \nolinkurl{general.sh}, \nolinkurl{reproduce.sh});
  \nolinkurl{natural89/} (\nolinkurl{verify_finite.py}, \nolinkurl{verify_infinite.py}, \nolinkurl{scan_exact.gp}, \nolinkurl{direct.gp});
  \nolinkurl{below89/} (C++/GMP \nolinkurl{all.cpp}, \nolinkurl{all24.cpp}, \nolinkurl{scan3.cpp}, \nolinkurl{scan4.cpp}, \nolinkurl{isolated.gp}, \nolinkurl{reproduce.sh});
  \nolinkurl{limit012/} (\nolinkurl{gap.gp}, \nolinkurl{check.py}, \nolinkurl{exact.gp}, \nolinkurl{density.py});
  \nolinkurl{closure012/} (\nolinkurl{test.py} consistency checks on $1{,}488$ natural and $1{,}066$ ordinary pairs);
  \nolinkurl{transfer012/} and \nolinkurl{intrinsic012/} (\nolinkurl{small.gp}, \nolinkurl{large.gp}, \nolinkurl{audit.py}, \nolinkurl{test.py}, \nolinkurl{replay.sh}; plus archived \nolinkurl{bridge012/} checks).
\end{itemize}

\bibliographystyle{plain}
\bibliography{references}

\end{document}